\documentclass[11pt]{article}
\usepackage[a4paper,left=25mm,right=25mm,top=2cm,bottom=2cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{xcolor,microtype,mathtools,amssymb,amsthm}
\usepackage{xurl,tikz,booktabs,caption}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,
  citecolor=blue,urlcolor=blue,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=2,
  pdfpagemode=UseOutlines,
  unicode=true,
 backref=page
 ]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifnum#1>0\relax\space\textup{\bfseries\small\fbox{cite: #2}}\fi}
\usepackage[notcite,notref]{showkeys}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{rem}[thm]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Lop}{\mathcal L}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\one}{\mathbf 1}

\newcommand{\dd}{\,d}
\newcommand{\eps}{\varepsilon}
\newcommand{\Sch}{\mathcal S}
\newcommand{\HH}{\mathbb H}
\newcommand{\bx}{\mathcal B}
\newcommand{\ang}{\mathbb S}
\newcommand{\wh}{\widehat}
\newcommand{\ii}{\mathrm i}

\newcommand{\dil}{\mathfrak d}
\newcommand{\op}{\operatorname}
\newcommand{\D}{\mathcal D}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{DOI: \nolinkurl{#1}}}
\hypersetup{pdftitle={Bochner-Riesz means on step-two Carnot groups},pdfauthor={Ye Zhang}}
\title{\Large\bfseries Bochner--Riesz means on step-two Carnot groups}
\author{Sheng-Chen Mao \and Ye Zhang}
\date{}
\begin{document}
\maketitle
\pdfbookmark[1]{Abstract}{abs}
\noindent\textbf{Abstract}. We determine the positive orders of almost everywhere Bochner--Riesz summability for sub-Laplacians on M\'etivier groups. Let $d$ and $Q$ be the topological and homogeneous dimensions. For $2\le p\le\infty$ and $\delta>0$, convergence for every $L^p$ function holds if and only if
\begin{equation*}
\delta>\max\left\{0,\frac Q2\left(\frac12-\frac1p\right)-\frac14,\frac{d-1}{2}-\frac Qp\right\}.
\end{equation*}
The same criterion holds along every prescribed sequence of radii tending to infinity. The necessary conditions hold on arbitrary step-two Carnot groups and, in particular, rule out the Euclidean convergence index on the three-dimensional Heisenberg group. The lower bounds rely on averages of dilated test functions and a Kakeya construction, and the upper bounds follow from local estimates for spectral projections and weighted kernel estimates derived from magnetic Schr\"odinger evolution. We also characterize the integrability of the Bochner--Riesz kernels, establish necessary conditions for restricted weak type of the individual means and Stein's square function, and improve the range of exponents for spectral multipliers on M\'etivier groups.



\section{Introduction}
The purpose of this paper is to determine the critical order of
Bochner--Riesz summability for sub-Laplacians on M\'etivier groups.
We establish matching necessary and sufficient conditions for
almost everywhere convergence of the means of positive order. The
necessary conditions extend to arbitrary step-two Carnot groups.
The two lower bounds arise from oscillatory test functions at
increasing radii and from the superposition of contributions
from distant annuli. The resulting threshold depends
on both the topological and homogeneous dimensions of the group.

\subsection{Background and notation}
The relation between spectral summability and the geometry of the
underlying group is central to our problem. In particular, we seek to
determine whether the Euclidean convergence index, expressed in terms
of the topological dimension alone, remains sufficient on noncommutative
groups.
For $2\le p\le\infty$ we use the Euclidean indices
\begin{equation}\label{eucl}
 b:=\frac12-\frac1p,\qquad
 \gamma_d(p):=db-\frac12,\qquad
 \delta_d(p):=\max\{0,\gamma_d(p)\}.
\end{equation}
Carbery, Rubio de Francia and Vega~\cite{CRV88} proved almost everywhere
convergence in $\R^d$ for every $f\in L^p$ when $\delta>\delta_d(p)$.
The same index occurs in the Euclidean maximal problem (see
\cite[Theorem~10.1]{OAI26} for a recent preprint on the maximal bound
for $2\le p<\infty$).
The corresponding problems on Carnot groups involve a further
distinction: the least order for almost everywhere convergence
need not coincide with the least order for boundedness of a single
mean. We investigate these thresholds separately.

Throughout, $G$ is a connected, simply connected nilpotent Lie group
with stratified Lie algebra $V\oplus Z$, $[V,V]=Z\ne\{0\}$ and
$[V,Z]=[Z,Z]=0$. Write
\[
 m:=\dim V,\qquad k:=\dim Z,\qquad d:=m+k,\qquad Q:=m+2k .
\]
Here $Z$ denotes the second layer, which may be strictly smaller than
the center. We endow $V$ and $Z$ with inner products and denote by $X_1,\ldots,X_m$ the
left-invariant vector fields associated with an orthonormal basis of $V$.
For $\mu\in Z^*$ let $J_\mu$ be the skew-symmetric endomorphism of $V$
defined by $\langle J_\mu z,z'\rangle:=\mu([z,z'])$.
The sub-Laplacian and the associated Bochner--Riesz operators are
\begin{equation}\label{br}
 \Lop:=-\sum_{j=1}^m X_j^2,\qquad
 B_R^\delta:=\big(1-\Lop/R^2\big)_+^\delta,\qquad
 B_*^\delta f:=\sup_{R>0}|B_R^\delta f|.
\end{equation}
Throughout, $R>0$, $\delta\ge0$ and $t_+^0=\one_{(0,\infty)}(t)$.
We use the nonnegative self-adjoint realization of $\Lop$ on $L^2(G)$.
For $f\in\Sch(G)$ the spectral calculus gives a continuous representative
of each mean, by inserting a smooth spectral cutoff on the output.
An operator is said to be of restricted weak type $(p,p)$,
$1<p<\infty$, if it is bounded from $L^{p,1}$ to $L^{p,\infty}$.

Recall that $G$ is of M\'etivier type if, for every $\mu\in Z^*\setminus
\{0\}$, the skew-symmetric bilinear form $(z,z')\mapsto\mu([z,z'])$
on $V$ is nondegenerate. Groups of Heisenberg type satisfy the
additional identity $J_\mu^2=-|\mu|^2 I$ for a suitable inner product
on $Z$, with the inner product on $V$ fixed above. In particular
$\HH^n$ denotes the Heisenberg group with $(m,k)=(2n,1)$.

We identify $G$ with $\R^m\times\R^k$ by means of exponential coordinates.
The group law and the dilations are
\begin{equation}\label{grp}
 (z,u)(z',u'):=(z+z',u+u'+[z,z']/2),\qquad
 \dil_t(z,u):=(tz,t^2u).
\end{equation}
We use Lebesgue measure as Haar measure. Our convention for left-invariant
operators is $Tf(x)=\int_G f(y)K_T(y^{-1}x)\dd y$.
We denote by $\rho_G$ the Carnot--Carath\'eodory distance from the identity.
By homogeneity and compactness of the unit sphere, $\rho_G(z,u)\sim |z|+|u|^{1/2}$. The constants in $\lesssim$
and $\sim$ may depend on the group, the inner products, $p,\delta$
and the fixed smooth functions occurring in the proof.

We write $\Sch$ for the Schwartz space, $C_0$ for continuous
functions vanishing at infinity, $\one_E$ for an indicator and
$\Subset$ for compact containment. Throughout, $1/p'=1-1/p$.

To describe the known convergence ranges, for $q>1$ and
$2\le p\le\infty$ we set
\begin{equation}\label{old}
 E_q(p):=\frac{d-1}{2}-\frac{(d-1)q}{(q-1)p}.
\end{equation}
Gorges and M\"uller~\cite{GM02} proved almost everywhere convergence
on Heisenberg groups for $\delta>0$ and $\delta>E_Q(p)$.
By Horwich and Martini~\cite[Theorem~1.1]{HM21}, convergence holds
on groups of Heisenberg type for $\delta>0$ and
$\delta>E_{2Q-d}(p)$. In both works the analysis reduces the
convergence problem to weighted $L^2$ estimates for maximal
means and then to estimates for spectral projections. These
results do not determine the least positive order for convergence
at a given $p$. Moreover, the question of replacing $q$ by $d$
in the sufficient condition $\delta>E_q(p)$ is explicitly
raised by Horwich and Martini~\cite[p.~1072]{HM21}. We determine
the optimal positive convergence orders on M\'etivier groups
and show that the Euclidean sufficient condition
$\delta>\delta_d(p)$ in \eqref{eucl} fails even on $\HH^1$.

\subsection{Main results}
We introduce three indices that describe the necessary conditions
and the convergence threshold. For $2\le p\le\infty$, with $b$ as in
\eqref{eucl}, let
\begin{equation}\label{crit}
 A(p):=\frac{Qb}{2}-\frac14,\qquad
 C(p):=\frac{d-1}{2}-\frac Qp,\qquad
 D(p):=\max\{0,A(p),C(p)\}.
\end{equation}
We first consider necessary conditions for the boundedness
of a single Bochner--Riesz mean.

\begin{thm}\label{fixed}
Let $G$ be a step-two Carnot group and $2<p<\infty$. Assume that
$B_1^\delta$ is bounded from $L^{p,1}(G)$ to $L^{p,\infty}(G)$. Then
\begin{equation}\label{eobs}
 \delta>\max\{0,A(p)\},\qquad \delta\ge\gamma_d(p).
\end{equation}
\end{thm}

For strong type, the bound involving $\gamma_d$ is discussed in
Horwich and Martini~\cite[p.~1072]{HM21} and attributed to Martini
in M\"uller, Niedorf, Seeger and Stovall~\cite[p.~4]{MNSS26}.
Our proof establishes the bound $\delta\ge\gamma_d(p)$ in
\eqref{eobs} for restricted weak type. Its principal contribution
is the strict inequality involving $A(p)$. At order zero we
also invoke Fefferman's ball multiplier theorem~\cite{Fef71}.
By self-adjointness and Lorentz duality the necessary conditions
apply to $1<p<2$ with $p$ replaced on the right by $p'=p/(p-1)$.

From the indices in \eqref{eucl} and \eqref{crit}, we have
$A(p)-\gamma_d(p)=1/4-mb/2$. Consequently
\begin{equation}\label{eint}
 A(p)>\delta_d(p)\quad\Longleftrightarrow\quad
 \frac{2Q}{Q-1}<p<\frac{2m}{m-1}.
\end{equation}
In particular, if $p=2d/(d-1)$, then $\gamma_d(p)=0$ and
$A(p)=k/(4d)$. For instance, on $\HH^1$ the operator $B_1^{1/24}$ fails
to map $L^{3,1}$ to $L^{3,\infty}$. A single smooth angular cutoff
suffices for this example. The strict inequality at $A(p)$ will require
a family of such cutoffs.

For almost everywhere convergence the behavior at large $p$
is governed by an additional necessary condition, $\delta>C(p)$.
The two conditions together lead to the following convergence theorem.

\begin{thm}\label{main}
Let $G$ be a step-two Carnot group and $2\le p\le\infty$.
Let $(S_i)$ be any sequence of positive radii tending to infinity.
\begin{itemize}
\item[(i)] If $0\le\delta\le\max\{A(p),C(p)\}$, there exist
a function $f\in L^p(G)\cap C_0(G)$ and a subsequence $(R_j)$ of $(S_i)$ such that
\begin{equation}\label{div}
 \limsup_{j\to\infty}|B_{R_j}^\delta f(x)|=\infty
 \quad\text{for almost every }x\in G .
\end{equation}
Moreover, $\varphi(\Lop)f\in\Sch(G)$ for every $\varphi\in C_c^\infty(\R)$.
If $\delta\le C(p)$ one can arrange $|B_{R_j}^\delta f(x)|\to\infty$
at every point. In the full range of~(i), \eqref{max} below fails
on every bounded set of positive measure, even on Schwartz inputs
and with the supremum restricted to the $S_i$.
\item[(ii)] Assume in addition that $G$ is of M\'etivier type.
If $\delta>D(p)$, then for every bounded measurable subset $E$ of $G$,
\begin{equation}\label{max}
 \|\one_E B_*^\delta f\|_2\lesssim_{E,p,\delta}\|f\|_p .
\end{equation}
In particular $B_R^\delta f\to f$ almost everywhere as $R\to\infty$
for all $f\in L^p(G)$.
\end{itemize}
\end{thm}

For the functions in Theorem~\ref{main}(i), we define the mean
$B_R^\delta f$ from \eqref{br} by the $L^2$ calculus applied to
$\varphi(\Lop)f$, where $\varphi\in C_c^\infty(\R)$ equals one
near $[0,R^2]$. Independence of the cutoff follows from the spectral
theorem after inserting a third cutoff equal to one on the supports
of any two cutoffs under consideration. Equivalently, the mean is the
uniform limit obtained from uniformly bounded smooth approximations
of its multiplier with common compact support and pointwise
convergence. Indeed, on the spectrally localized Schwartz function
these approximations converge in $L^2$, and a common smooth spectral
cutoff on the output maps $L^2$ to $L^\infty$. This convention specifies the
divergence statement even when the kernel is not in $L^{p'}$.

\begin{cor}\label{sharp}
On a M\'etivier group, for $2\le p\le\infty$ and $\delta>0$, almost
everywhere convergence for every $f\in L^p(G)$ holds precisely when
$\delta>D(p)$. The same equivalence holds along any fixed sequence
of radii tending to infinity, in particular along the dyadic radii.
\end{cor}

The divergent function may depend on the sequence.
A different threshold governs absolute convergence of the
convolution for all $L^p$ inputs at every point.

\begin{prop}\label{kern}
On a M\'etivier group, for $2\le p\le\infty$, $\delta\ge0$ and $R>0$,
the kernel $K_R$ of $B_R^\delta$ satisfies
\begin{equation}\label{ekern}
 K_R\in L^{p'}(G)\quad\Longleftrightarrow\quad
 \delta>\max\{C(p),kb-1/2\}.
\end{equation}
\end{prop}

Indeed, absolute convergence at the identity for every $L^p$ input
is equivalent to $K_R\in L^{p'}$. Necessity follows from the uniform boundedness principle
applied to the bounded, compactly supported truncations of $|K_R|$,
followed by monotone convergence.
Since $A(p)-(kb-1/2)=mb/2+1/4$, the convolution formula always
applies in Theorem~\ref{main}(ii). On $\HH^1$ at $p=3$ the right-hand
threshold in \eqref{ekern} is $-1/3$. Thus even the divergent means
of orders $0\le\delta\le1/12$ there are ordinary convolutions.
The term $kb-1/2$ in \eqref{ekern} is needed, for example, on the quaternionic
Heisenberg group with $(m,k)=(4,3)$ at $p=10/3$, where it equals
$1/10$ and $C(p)=0$.

\subsection{Critical orders and examples}
We describe the range in Corollary~\ref{sharp} and illustrate the
role of the second layer by comparing several groups.
For $p_0:=2Q/(Q-1)$ and $p_2:=2Q/(m-1)$, the definition
\eqref{crit} of $D(p)$ yields
\begin{equation}\label{dcase}
 D(p)=\begin{cases}
 0 & 2\le p\le p_0,\\
 A(p) & p_0<p\le p_2,\\
 C(p) & p_2<p\le\infty .
 \end{cases}
\end{equation}
Indeed $A(p_0)=0$ and $A(p_2)=C(p_2)=k/2$.
On $\HH^n$ one has
\[
 D(p)=\max\left\{0,\frac{2n+1}{4}-\frac{n+1}{p},
                         n-\frac{2n+2}{p}\right\}.
\]
In particular $D(3)=1/12$ and $D(4)=1/4$ on $\HH^1$.

By Theorem~\ref{main}(i), the full family at order zero
has divergence examples for $p\ge p_0$ on every step-two group. We leave open here
the continuous-radius question for unrestricted $L^p$ data with
$2\le p<p_0$. At $p=2$ convergence along lacunary radii
$R_{j+1}/R_j\ge c>1$ follows from a spectral square-function
estimate. Indeed, let $\chi_0\in C_c^\infty(\R)$ equal one near
$[0,1/2]$. The differences
$B_{R_j}^0-\chi_0(\Lop/R_j^2)$ have boundedly overlapping spectral
supports, so their squares in modulus are summable almost everywhere
by the spectral theorem. The smooth terms converge by the approximate
identity property of their dilated Schwartz kernels.

For all radii, Meaney, M\"uller and Prestini~\cite{MMP07} proved
convergence on connected Lie groups under the condition
$\log(2+\Lop)f\in L^2$. Inversion interchanges their right-invariant
convention with ours. See also M\"uller and Prestini~\cite{MP10}
for anisotropic spectral cutoffs and Chen, Duong and Yan~\cite{CDY22}
for a logarithmic criterion under spectral projection hypotheses
on a nonnegative self-adjoint operator. On Heisenberg groups,
Garg and Jotsaroop~\cite{GJ22} proved localization off the support for
compactly supported $L^2$ data.

An immediate consequence of Corollary~\ref{sharp} is that two groups of
Heisenberg type of the same topological dimension can have different
critical indices for almost everywhere convergence. Indeed, let
$G_1=\HH^3$ and let $G_2$ be the quaternionic Heisenberg group with
one quaternionic horizontal variable. The pairs $(m,k)$ are $(6,1)$
and $(4,3)$, respectively. At $p=7/3$ we obtain
\[
 D_{G_1}(7/3)=\frac1{28},\qquad D_{G_2}(7/3)=\frac3{28}.
\]
Thus at order $1/14$ all $L^{7/3}$ functions on $G_1$ enjoy almost
everywhere convergence, while on $G_2$ there is an $L^{7/3}$ function
for which \eqref{div} holds.

Another consequence concerns the distinction between convergence and
boundedness. If $2m/(m-1)<p<\infty$, then $D(p)<\gamma_d(p)$, since
$\gamma_d(p)-C(p)=k/p$. Thus on a M\'etivier group, for
\[
              D(p)<\delta<\gamma_d(p),
\]
almost everywhere convergence holds for all $L^p$ functions, whereas
even a single mean fails to be of restricted weak type $(p,p)$.
For example one may take $p=6$ and $5/12<\delta<1/2$ on $\HH^1$,
see Figure~\ref{fheis}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=22cm,y=4.2cm,font=\small]
\definecolor{ink}{RGB}{12,66,103}
\definecolor{ochre}{RGB}{157,64,15}
\fill[ink!13] (0,1)--(.25,.25)--(.125,.5)--cycle;
\fill[ochre!22] (.25,.25)--(.333333,0)--(.375,0)--cycle;
\foreach \x/\lab in {.125/{1/8},.25/{1/4},.333333/{1/3},.375/{3/8},.5/{1/2}}{
  \draw[gray!20] (\x,0)--(\x,1);
  \draw (\x,0)--(\x,-.017) node[below] {\scriptsize$\lab$};}
\foreach \y/\lab in {.25/{1/4},.5/{1/2},.75/{3/4},1/1}{
  \draw[gray!20] (0,\y)--(.5,\y);
  \draw (0,\y)--(-.003,\y) node[left] {\scriptsize$\lab$};}
\draw[->] (0,0) node[below left]{\scriptsize$0$}--(.525,0) node[right] {$1/p$};
\draw[->] (0,0)--(0,1.08) node[above] {$\delta$};
\draw[ink,very thick] (0,1)--(.125,.5)--(.375,0)--(.5,0);
\draw[ochre,thick,dashed] (0,1)--(.333333,0)--(.5,0);
\draw[ink,very thick] (.276,.91)--(.31,.91) node[right,black] {$D(p)$};
\draw[ochre,thick,dashed] (.276,.77)--(.31,.77) node[right,black] {$\delta_3(p)$};
\fill[ink] (.1666667,.458333) circle (1.3pt);
\draw[ink,thin] (.1666667,.458333)--(.197,.60) node[right,black] {\scriptsize $(1/6,11/24)$};
\fill[ochre] (.333333,.0416667) circle (1.3pt);
\draw[ochre,thin] (.333333,.0416667)--(.367,.215) node[right,black] {\scriptsize $(1/3,1/24)$};
\end{tikzpicture}
\caption{Positive orders on $\HH^1$. At $(1/6,11/24)$ the means
converge almost everywhere although a single mean fails to be of
restricted weak type. At $(1/3,1/24)$ divergence occurs above the
Euclidean index.}\label{fheis}
\end{figure}

\subsection{Spectral multipliers and square functions}
Our results also impose a necessary condition on the regularity
of a spectral multiplier for a fixed $p$. For Euclidean lower
bounds see Martini and M\"uller~\cite{MM16} and Martini, M\"uller and
Nicolussi Golo~\cite[Theorem~1.1]{MMNG23}. For the dependence of weak type $(1,1)$ multiplier
regularity on the bracket in degenerate examples, see the preprint
of Mao and Zhang~\cite{MZ26}. Here we study restricted weak type at a
fixed $p>2$, including on nondegenerate groups.
Let $H^s(\R)$ denote the $L^2$ Sobolev space.
For $s>0$ and $f\in\Sch(G)$, Stein's square function is
\begin{equation}\label{stein}
 \mathcal G_s f(x):=
 \left(\int_0^\infty |r\partial_r B_r^s f(x)|^2\,\frac{\dd r}{r}\right)^{1/2}.
\end{equation}
The derivative is taken almost everywhere in $r$ using the locally
absolutely continuous representative justified in Section~\ref{snec}.
\begin{cor}\label{cmult}
Let $G$ be a step-two Carnot group, $2<p<\infty$ and $s>0$. Assume that
\begin{equation}\label{band}
 \|F(\Lop)f\|_{p,\infty}\lesssim
      \|F\|_{H^s(\R)}\|f\|_{p,1}
       \qquad\text{for all }F\in C_c^\infty((1/2,2))
\end{equation}
or that $\mathcal G_s$ in \eqref{stein} is bounded from $L^{p,1}$ to $L^{p,\infty}$.
Then
\begin{equation}\label{e012}
      s>\max\left\{\frac12,\frac Q2\left(\frac12-\frac1p\right)+\frac14\right\},
      \qquad s\ge d\left(\frac12-\frac1p\right).
\end{equation}
In particular $s>1/2+k/(4d)$ for $p=2d/(d-1)$.
\end{cor}

There is a complementary sufficient condition for large $p$.
For comparison with the restriction estimates, it is convenient
to state it in terms of the dual exponent $q$. We set
\begin{equation}\label{qk}
 q_k:=\frac{2(k+1)}{k+3},\qquad \beta:=\frac1q-\frac12
 \quad (1\le q\le q_k).
\end{equation}
\begin{prop}\label{posm}
Let $G$ be of M\'etivier type and $1\le q\le q_k$.
For $s>d\beta$ and $F\in H^s(\R)$ supported in
$[1/2,2]$,
\[
 \|F(\Lop)\|_{q\to q}\lesssim_{q,s}\|F\|_{H^s}.
\]
Consequently $B_R^\delta$ is bounded uniformly in $R$ on both
$L^q$ and $L^{q'}$ if $\delta>d\beta-1/2$.
\end{prop}

For $k>1$ and $q_k'\le p<\infty$, the lower and upper bounds
for the order of individual means thus agree apart from the endpoint.
For $k=1$ the proposition gives only $q=1$.

\subsection{Comparison with earlier work}
We place the convergence and multiplier results in the context of
the known global $L^p$ bounds, emphasizing the dependence on the
two dimensions $d$ and $Q$ and the distinction between the operators
under consideration.

Christ~\cite{Chr91} and Mauceri and Meda~\cite{MM90} established
multiplier theorems on nilpotent and stratified groups with regularity
controlled by the homogeneous dimension. The work of M\"uller and
Stein~\cite{MS94} and Hebisch~\cite{Heb93} identified the topological
dimension as the relevant dimension for the multiplier theorem on
Heisenberg and related groups. In the study of summability, the
distinction between local and global maximal estimates is essential.
For $p\ge2$, Mauceri and Meda~\cite[Corollary~2.8]{MM90} proved
global maximal boundedness on stratified groups for $\delta>(Q-1)b$.
On M\'etivier groups the global maximal bound holds for
$\delta>(d-1)b$. To see this, use the argument of
Horwich and Martini~\cite[Section~3]{HM21}. Since a M\'etivier group is $k$-capacious, by
Martini~\cite[Propositions~3.9(i), 4.1 and Corollary~4.3]{Mar12},
with one operator and $q=2$, we have
$\|K_{F(\Lop)}\|_1\lesssim_s\|F\|_{H^s}$ on a fixed annulus for
$s>(Q-k)/2=d/2$. For a smooth multiplier localized near the spectral boundary
in an interval of width $h$ (as in \cite[(1.9)]{HM21}), the corresponding norm of the supremum over dilations is
$O_s(h^{1/2-s})$ on $L^\infty$. The corresponding maximal $L^2$ bound is
$O(1)$ by \cite[Proposition~3.2]{HM21}. Interpolation and summation
with weights $h^\delta$ yield the asserted bound.

We now compare the convergence ranges $\delta>E_q(p)$ in \eqref{old}
with the sharp positive order $D(p)$ in \eqref{crit}.
The improvement can be read off from
\[
 E_{2Q-d}\ge E_Q=\frac{2(d-1)}{Q-1}A,\qquad
 E_Q-C=\frac{Qk}{(Q-1)p}.
\]
Since $2(d-1)>Q-1$, we have $D(p)<E_Q(p)$ for $p_0<p<\infty$.
In particular, the endpoint $p_0$ in \eqref{dcase} of the interval on which
every positive order suffices for convergence is sharp on
Heisenberg groups. As for the question posed by Horwich and Martini~\cite[p.~1072]{HM21}
concerning $q=d$ in \eqref{old}, we obtain a negative answer
from Theorem~\ref{main}(i), already on $\HH^1$.
The separate question posed there about a global maximal bound in
the original convergence range remains open. Indeed $E_q-\gamma_d=(q-d)/((q-1)p)$ for $q=Q,2Q-d$,
and $E_q\ge A$ whenever $A\ge0$.
We also establish the estimate at exponent one in the dual trace
problem of Horwich and Martini~\cite[(1.21)]{HM21}, with their
convention on losses. In Section~\ref{strac} we determine the
sharp logarithmic loss on the final central frequency block.

For the standard twisted Laplacian on $\R^m$, $m$ even, Jeong,
Lee and Ryu~\cite[Theorem~1.1]{JLR24} obtained the threshold
$\max(0,mb-1/2)/2$ for almost everywhere convergence, away
from equality. This operator models a nonzero central Fourier
fiber of the standard Heisenberg sub-Laplacian up to scaling.
In two real dimensions at $p=3$ every positive order suffices
both for almost everywhere convergence by \cite{JLR24} and for
uniform $L^3$ bounds on the individual means by
\cite[Theorem~1.1]{JLR25}. On $\HH^1$ we require $\delta>1/12$
at the same $p$. For a different obstruction to $L^p$ bounds for
Hermite expansions see Lee and Ryu~\cite{LR22}.

Related estimates for a single spectral projection include the sharp
$L^2$ to $L^p$ estimates for the twisted Laplacian of Koch and
Ricci~\cite{KR07}. M\"uller~\cite{Mul90} showed that the conventional
Stein--Tomas type restriction estimate fails on the Heisenberg group.
Niedorf~\cite[Theorem~1.1]{Nie26a} instead uses a joint spectral cutoff
and estimates for clusters of eigenvalues of anisotropic twisted
Laplacians to obtain restriction estimates on general two-step groups.

For M\'etivier groups, Niedorf~\cite[Theorem~1.1]{Nie25} proved a
multiplier theorem under the uniform $H^s$ condition on rescaled
annuli for $s>db$ and $q_{m,k}'\le p<\infty$, stated here by
duality. The same work establishes uniform bounds for the individual
means for $\delta>\gamma_d(p)$ and $q_{m,k}'\le p\le\infty$.
Here $q_{m,k}'=q_k'$ except for the pairs $(8,6)$ and $(8,7)$
listed in the table below. By Niedorf~\cite[Theorem~1.1]{Nie24},
on groups of Heisenberg type the corresponding threshold is
$q_k'=2(k+1)/(k-1)$ throughout, interpreted as $\infty$ for $k=1$.
For comparison, $\mathfrak p_G$ denotes the lower endpoint for
the finite $p$ range in Singh~\cite[Theorem~1.2]{Sin26}. These
thresholds and the range of Proposition~\ref{posm} are compared
in the following table.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
 & \multicolumn{2}{c}{Individual means} & Global maximal means\\
\cmidrule(lr){2-3}\cmidrule(l){4-4}
$(m,k)$ & $q_{m,k}'$ in \cite{Nie25} & $q_k'$ in Proposition~\ref{posm}
 & $\mathfrak p_G$ in \cite{Sin26}\\
\midrule
$(4,3)$ & $4$ & $4$ & $6$\\
$(8,6)$ & $17/5$ & $14/5$ & $17/5$\\
$(8,7)$ & $14/3$ & $8/3$ & $14/3$\\
Other pairs & $q_k'$ & $q_k'$ & $q_k'$\\
\bottomrule
\end{tabular}
\end{center}
The case $(4,3)$ in Niedorf~\cite{Nie25} relies on a weighted
estimate in the second layer. Our proof combines the restriction
estimates of Niedorf~\cite{Nie26a} with localization in both
layers and removes the two exceptions for fixed-annulus multipliers
and individual means. The last column refers only to finite
large $p$ and is discussed below.

On $\HH^n$, M\"uller, Niedorf, Seeger and Stovall~\cite[Theorem~1.1
and Corollary~1.2]{MNSS26} use square functions for the wave equation.
For $p\ge 2(d+1)/(d-2)$ they obtain individual bounds for
$\delta>\gamma_d(p)$ and, for finite $p$, multiplier estimates for
$s>db$. All these finite large $p$ ranges lie above $2m/(m-1)$,
outside \eqref{eint}. For certain degenerate groups,
Niedorf~\cite{Nie26b} obtains multiplier estimates by resolving the
kernel directions on caps of the central frequency sphere.

For $\mathfrak p_G\le p<\infty$, Singh~\cite[Theorem~1.2 and
Corollaries~1.11, 1.13]{Sin26} obtains bounds for Stein's square
function $\mathcal G_s$ in \eqref{stein} for $s>db$, and maximal
bounds and almost everywhere convergence for $\delta>\gamma_d(p)$.
For groups of Heisenberg type $\mathfrak p_G=q_k'$.
There is no finite $p>2$ in this range when $k=1$.
At $p=2$ the maximal bound for $\delta>0$ already follows from
\cite[Corollary~2.8]{MM90}.

\begin{rem}
There are two possible readings of the index in
Singh~\cite[Conjecture~1.12]{Sin26}. Section~1.1 uses a lower cutoff
of zero. In Section~1.2 the displayed definition uses $1/2$, whereas
the identity $\alpha_d(p)+1/2=\max\{db,1/2\}$ in Theorem~1.2
agrees with the former convention. The difference may be typographical.
With cutoff zero the conjecture asks for global maximal boundedness
at $\delta>\delta_d(p)$ for $p\ge2$. By Theorem~\ref{fixed},
this bound fails even for an individual mean. %With cutoff $1/2$ the question is unaffectedby our counterexamples. Indeed $k\le m-1$ on a M\'etivier group,since $\mu\mapsto J_\mu z$ embeds $Z^*$ into $z^\perp$ for $z\ne0$.If $A(p)>\gamma_d(p)$, then $b<1/(2m)$ and $A(p)<k/(2m)<1/2$. Also $C(p)\le\gamma_d(p)$. The two conventions coincide throughout the finite large $p$ range of the positive results just cited.
\end{rem}

Niedorf~\cite[Section~1.2]{Nie25} raises the question whether the
uniform $H^s$ condition on rescaled annuli with
$s>\max\{d|1/p-1/2|,1/2\}$ is sufficient in general for spectral
multiplier estimates. In view of Corollary~\ref{cmult}, the
answer is negative even on $\HH^1$. At $p=3$, for instance, one has
$\max\{db,1/2\}=1/2$, whereas $s>7/12$ is necessary.
In particular $s=13/24$ does not suffice. The multiplier obstruction
also applies at $p'=3/2$ by duality. Sufficiency of the stronger
$L^\infty$-Sobolev condition at the Euclidean order is a separate
problem.

\subsection{Methods and organization}
The lower and upper bounds both exploit the size of the central
frequency, but require different uses of the geometry. We first
explain how $A(p)$ and $C(p)$ in \eqref{crit} arise from the
oscillatory integral estimates. For this purpose, consider a
test function supported at distance comparable to $L$, with
$B_R^\delta f$ evaluated in a bounded neighborhood of the identity. After a dilation the large
parameter is $\lambda=RL$. A regular part of the kernel contributes
$\lambda^{(d-1)/2-\delta}$. The horizontal gradient of the phase takes values in $\ang^{m-1}$.
With a suitable amplitude in the test function we obtain a contribution of size
\[
 L^{-Q/p}(RL)^{(d-1)/2-\delta}R^{-(m-1)/2}.
\]
Taking $R=L$ gives $R^{2(A(p)-\delta)}$, while keeping $R$ fixed
gives the power $L^{C(p)-\delta}$.

There is a difficulty in using such a calculation for a single
Bochner--Riesz mean. A parametrix restricted to short times does not account for the
other times in the Fourier representation of the multiplier.
For fixed-time wave estimates on M\'etivier groups, Martini and
M\"uller~\cite{MM26} use Fourier integral operators with complex
phase. Here we need a single regular branch for a lower bound.
We average dilates of the test function over a parameter interval
of characteristic length $(RL)^{-1}$. This localizes time
in the kernel formula. The observation point also moves under the
dilations. Expanding with respect to this displacement gives a sequence
of kernels with the same phase, and each further term gains a factor
$L^{-1}$. The freedom to choose the angular support of the input then
allows us to use the Kakeya construction of Fefferman~\cite{Fef71} at the endpoint $A(p)$.

For the sufficient condition we localize the output in a fixed ball. A commutator
estimate gives a bound for the mass of a spectral cluster in a horizontal
ball. Along each ray in the dual of $Z$ the spectral projections are
conjugate by dilations. This enables us to take advantage of the length
of the radial interval on which each spectral value contributes. We next estimate the volume of the region on which the data
must be localized. We control position and magnetic momentum along the
Schr\"odinger evolution in each central Fourier fiber. The resulting
weighted kernel estimates are uniform through eigenvalue crossings.
They also yield Proposition~\ref{posm} by a covering argument.

The article is organized as follows. In Section~\ref{sosc} we derive an asymptotic formula for the
averaged kernels. We apply it in Sections~\ref{snec} and~\ref{sdiv}
to the necessary conditions for boundedness and to the divergence
examples, respectively. In Section~\ref{strac} we establish local
estimates for spectral projections, including their weighted trace
consequences. In Section~\ref{sloc} we derive the localization estimates
and prove Proposition~\ref{posm}. Finally, in Section~\ref{sum} we
complete the proof of Theorem~\ref{main}(ii) and establish the
kernel criterion in Proposition~\ref{kern}.

\section{Oscillatory integrals and test functions}\label{sosc}

We construct test functions from a regular point of the phase of
the sub-Laplacian propagator. The two ingredients are a coordinate system
adapted to its horizontal gradient and an average of dilations that
localizes the time integral without changing the operator being tested.

We use the central Fourier transform
$\wh f(z,\mu):=\int_{\R^k}e^{-\ii\mu\cdot u}f(z,u)\dd u$
and write $D_u:=-\ii\nabla_u$. In the chosen orthonormal basis of $V$,
we identify $J_\mu$ with its matrix and set $A_\mu:=(-J_\mu^2)^{1/2}$.
Then $\wh{\Lop f}(\cdot,\mu)=H_\mu\wh f(\cdot,\mu)$, where
\begin{equation}\label{mag}
 \Pi:=-\ii\nabla_z+J_\mu z/2,\qquad H_\mu:=\Pi^2 .
\end{equation}
Here $\Pi^2=\sum_{j=1}^m\Pi_j^2$, and $H_\mu$ denotes the
self-adjoint closure on
$\Sch(\R^m)$. Indeed, in orthogonal coordinates
$J_\mu$ splits into planar blocks and a zero block. In each nonzero
block, a quadratic phase change, a partial Fourier transform and
a linear shear reduce the operator to a harmonic oscillator tensored
with the identity. The zero block contributes a free Laplacian.
All these changes preserve $\Sch$, and finite Hermite sums tensored
with Schwartz functions in the other variables form a core, as follows
by truncation in the Hermite and Fourier variables.
The partial Fourier transform identifies $\Lop$ with the direct
integral of the operators $H_\mu$ in \eqref{mag}. Indeed, the fiber resolvents are
measurable by the common core and continuous dependence on $\mu$
there (approximate resolvent data by $(H_{\mu_0}+\ii)v$ for
$v\in\Sch$). The direct integral agrees on $\Sch(G)$ with the
essentially self-adjoint sub-Laplacian. Thus $\Lop$ and $D_u$
strongly commute and the fiber description holds for Borel spectral
projections as well. All central Fourier inversions carry the factor
$(2\pi)^{-k}$.

Since $\Lop$ is a positive Rockland operator, by Hulanicki's
theorem~\cite{Hul84} the map $F\mapsto K_{F(\Lop)}$ from $\Sch(\R)$ to $\Sch(G)$ is continuous.
The assertion for $\exp(-t\Lop)$ follows by extending the scalar multiplier
smoothly to the negative half-line with a cutoff. Thus bounded smooth families on a common compact spectral support have kernels bounded in
every Schwartz seminorm. The kernel of $F(\Lop/R^2)$ is obtained by dilation:
\begin{equation}\label{kdil}
 K_{F(\Lop/R^2)}=R^Q K_{F(\Lop)}\circ\dil_R.
\end{equation} In particular the heat kernel at
time $t$ has $L^2$ norm comparable to $t^{-Q/4}$. Integration against
$t^{s-1}e^{-t}/\Gamma(s)$ gives an $L^2$ kernel for $(1+\Lop)^{-s}$
when $s>Q/4$.

We use the Mehler formula in Martini and M\"uller~\cite[Proposition~4]{MM16}.
For $\operatorname{Re}w>0$ it reads
\begin{equation}\label{e017}
 \wh K_{\exp(-w\Lop)}(z,\mu)
 =(4\pi)^{-m/2}
 \det\left(\frac{A_\mu}{\sinh(w A_\mu)}\right)^{1/2}
 \exp\left(-\frac14\langle A_\mu\coth(w A_\mu)z,z\rangle\right).
\end{equation}
The values at the zero eigenvalue are understood by continuity and the
square root is continued from $w>0$. We use the same convention for
other removable singularities below.

\subsection{Regular phase and angular coordinates}
For the lower bounds we use the construction of a regular
point of the phase in Martini and M\"uller~\cite[Propositions~5--6]{MM16}.
We also require local coordinates in which the horizontal gradient
of the critical value varies independently over a spherical cap.

For $|t|<\pi$ let $T(t):=t\cot t$, $S_0(t):=t/\sin t$. If
$\|J_\theta\|<\pi$ and $\sigma>0$, set
\begin{align}
 F(z,\theta)&:=\tfrac14\langle T(\ii J_\theta)z,z\rangle,\qquad
 P(z,u,\theta):=\theta\cdot u+F(z,\theta), \notag\\
 \Phi(z,u,\sigma,\theta)&:=\sigma+\sigma^{-1}P(z,u,\theta).
 \label{e018}
\end{align}
The matrix functions here are real and symmetric since the scalar
functions are even. By the result of Martini and M\"uller~\cite[Propositions~5--6, (13)]{MM16} there are $z_*\ne0$ and
$\theta_0$ with $\|J_{\theta_0}\|<\pi$ for which
$F_{\theta\theta}(z_*,\theta_0)$ is invertible. Indeed the group and
sub-Laplacian here satisfy their two-step hypotheses, and with
$z_*=2y_0$ our Hessian is the negative of the central Hessian in
their phase. With their norm on $Z^*$,
$\|J_{\theta_0}\|_{\mathrm{op}}\le\|J_{\theta_0}\|_{\mathrm{HS}}<1$, so
the point lies in the stated analytic region. The determinant along $t\theta_0$ is real analytic
near $[0,1]$ and nonzero at $1$, so we can take a regular
$\theta_*=t\theta_0$ arbitrarily close to zero.

We set $u_*=-F_\theta(z_*,\theta_*)$. At $u=-F_\theta(z,\theta)$ the identity
$T(t)-tT'(t)=S_0(t)^2$ gives
\begin{equation}\label{Pcrit}
 P(z,u,\theta)=\tfrac14|S_0(\ii J_\theta)z|^2.
\end{equation}
Rescaling $z_*,u_*$ by a group dilation we can assume $P=1$ there,
with $|z_*|$ as close to $2$ as we please. At $(z_*,u_*)$ the point
$(1,\theta_*)$ is critical for $\Phi$ in $(\sigma,\theta)$. At a critical
point the Hessian is
$\op{diag}(2/\sigma,F_{\theta\theta}/\sigma)$.
It follows that in a neighborhood $W$ of $(z_*,u_*)$ there is a unique
critical point $(\sigma,\theta)$ near $(1,\theta_*)$, depending smoothly
on $(z,u)$. We may take $1.9<|z|<2.1$ on $W$.

Let $S$ denote the critical value. Differentiation of \eqref{e018}
at the critical point yields
\begin{equation}\label{e020}
 S=2\sigma,\qquad
 \omega:=\nabla_H S=(X_1 S,\ldots,X_m S)
       =\frac{1}{2\sigma}\big(T(\ii J_\theta)+J_\theta\big)z .
\end{equation}
Since $T(t)^2+t^2=S_0(t)^2$, the identity \eqref{Pcrit} for
$P$ and the formula \eqref{e020} for $\omega$ imply $|\omega|=1$.
Moreover, $(\omega,\sigma,\theta)$ in \eqref{e020} are local
coordinates, whose inverse transformation is
\begin{equation}\label{inv}
 z=2\sigma\big(T(\ii J_\theta)+J_\theta\big)^{-1}\omega,\qquad
 u=-F_\theta(z,\theta).
\end{equation}
To verify this, we write $M=T(\ii J_\theta)+J_\theta$ and use
$M^{\mathsf T}M=S_0(\ii J_\theta)^2>0$. Thus $M$ is invertible,
and the inverse transformation \eqref{inv} gives
$P=\sigma^2$ in \eqref{Pcrit}. Shrinking $W$, we assume
that its image is a product of an open spherical cap and an open set in
$\R^{k+1}$. In these coordinates the Haar measure has a smooth strictly
positive density relative to $\dd\omega\dd\sigma\dd\theta$.

\subsection{Time localization by averaging}
The local coordinates just constructed allow us to extract the
contribution of a regular critical point of $\Phi$ in \eqref{e018}.
We introduce an average in the multiplier parameter to restrict the
Fourier integral to a neighborhood of that point.
Let $\chi\in C_c^\infty((1/2,2))$ equal to one near $1$.
We also choose $\zeta\in C_c^\infty(\R^k)$ equal to one near
$\theta_*$ and $\rho\in\Sch(\R)$ such that
$\wh\rho\in C_c^\infty(\R)$ and $\wh\rho(-1)\ne0$.
The supports of $\zeta$ and $\wh\rho$ are taken sufficiently
close to $\theta_*$ and $-1$, respectively. For $\lambda\ge1$, $h\in\R$,
let $K_\lambda^h$ be the convolution kernel of
\begin{equation}\label{kl}
  \chi(\Lop/\lambda^2)(1+h-\Lop/\lambda^2)_+^\delta
                \zeta(D_u/\lambda).
\end{equation}
We use the notation $\alpha=(d-1)/2$ in the kernel expansions.

\begin{lem}\label{lmom}
After shrinking $W$ we have, for each integer $j\ge0$,
\begin{equation}\label{asym}
 \int_\R t^j\rho(t)K_\lambda^{t/\lambda}(w)\dd t
 =\lambda^{\alpha-\delta}e^{\ii\lambda S(w)}
       \big(a_j(w)+O_{C^l}(\lambda^{-1})\big),\qquad w\in W ,
\end{equation}
where $a_j$ is smooth and $a_0$ never vanishes. The estimate holds
on compact subsets for every fixed $l$ and also when the integral is
restricted to $|t|<\eps\lambda$ for any fixed $\eps>0$.
\end{lem}
\begin{proof}
A preliminary bound for the kernels $K_\lambda^h$ defined
by \eqref{kl}, needed to justify the truncation in \eqref{asym}, is
\begin{equation}\label{crude}
 \|K_\lambda^h\|_{C^l}\lesssim_l
 \lambda^{Q+l}(1+|h|)^\delta .
\end{equation}
Indeed, insert smooth spectral cutoffs at scale $\lambda^2$ on the two
sides of the operator. Each has kernel of $L^2$ norm $O(\lambda^{Q/2})$
by the dilation formula \eqref{kdil} and Hulanicki's theorem
(see \cite{Hul84}). A horizontal derivative of the output cutoff introduces a factor
$\lambda$. A derivative in $u$ may be applied to the central
multiplier, introducing a factor $O(\lambda)$ in operator norm. Expressing
ordinary derivatives in terms of these derivatives and applying
Cauchy--Schwarz gives \eqref{crude}. This justifies the truncation in
the statement to arbitrary order, also after removal of the phase.

Let $G_j(q)=\int_\R t^j\rho(t)(q+t)_+^\delta\dd t$. With our Fourier
transform convention, in the sense of tempered distributions,
\[
 \wh G_j(\sigma)=\wh{(t^j\rho)}(-\sigma)
   \Gamma(1+\delta)e^{-\ii\pi(1+\delta)/2}\sigma^{-1-\delta}
 \quad(\sigma>0),
\]
and $\wh G_j$ vanishes for $\sigma\le0$. This follows by damping
$q_+^\delta$ by $e^{-\eps q}$ on the positive half-line and passing to
the limit. In particular $G_j$ is Schwartz. The scalar multiplier
under consideration, in the variable $s=\Lop/\lambda^2$, is
$\lambda^{-\delta}\chi(s)G_j(\lambda(1-s))$. Omitting $\chi$
introduces an error of order $O(\lambda^{-M})$ in each Schwartz
seminorm, for every $M$.
The same is true locally for the rescaled kernel and its derivatives, by the
continuity of the calculus of Hulanicki~\cite{Hul84}, scaling and convolution in $u$.

Fourier inversion involves $\exp(-\ii\sigma\Lop/\lambda)$.
On inserting $e^{-\epsilon\Lop}$ with $\epsilon>0$, we may use the
Mehler formula \eqref{e017}. For a given $\lambda$, we change variables
$\mu=\lambda\theta/\sigma$ and let $\epsilon\downarrow0$.
The cutoffs confine $(\sigma,\theta)$ to a compact subset of
$\{\sigma>0,\ \|J_\theta\|<\pi\}$, so the boundary value and
all fixed spatial derivatives pass through the integral. On the
operator side this limit follows from the Schwartz convergence of
the regularized scalar multipliers for fixed $\lambda$.
With $c=(2\pi)^{-k-1}(4\pi)^{-m/2}e^{-\ii\pi m/4}$ the expression
for the multiplier with $\chi$ omitted is
\[
 c\,\lambda^{m/2+k-\delta}\!
 \int e^{\ii\lambda\Phi(z,u,\sigma,\theta)}
 \wh G_j(\sigma)\zeta(\theta/\sigma)
 \frac{\det(S_0(\ii J_\theta))^{1/2}}{\sigma^{m/2+k}}
            \dd\theta\dd\sigma .
\]
Only the critical point in \eqref{e020} occurs on this support.
By stationary phase in $k+1$ variables (see H\"ormander~
\cite[Theorem~7.7.5]{Hor03}), we obtain an expansion about this
critical point. After factoring out the oscillation $e^{\ii\lambda S}$, the parameter-dependent Morse change of variables
leaves a fixed nonsingular quadratic form and a smooth amplitude.
This gives the stated bounds in every fixed $C^l$ norm by differentiating
the amplitude. Off that chart, integration by parts gives arbitrary
decay even after finitely many derivatives. The constant signature
factor is included in $a_j$, and $m/2+k-(k+1)/2=\alpha$.
Finally
$\wh G_0(1)\ne0$, which proves the assertion about $a_0$.
\end{proof}

\subsection{Test functions for individual means}

With the asymptotic formula \eqref{asym} we construct test
functions for $B_R^\delta$, with estimates uniform with respect
to the angular amplitude. Let $1\le R\le L$ and $\lambda:=RL$.
We choose product neighborhoods $W_0\Subset W_1\Subset W$
in the coordinates $(\omega,\sigma,\theta)$ from \eqref{e020}.
Throughout the construction $a\in C_c^\infty(W_0)$.
Our initial function is
\begin{equation}\label{e026}
 g(y):=L^{-Q/p}e^{-\ii\lambda S(w)}a(w),\qquad
                  w=\dil_{1/L}(y^{-1}),
\end{equation}
where $g$ is extended by zero. Write $\D_\beta f:=f\circ\dil_\beta$ and
$\beta_h:=(1+h)^{-1/2}$ for $|h|<\eps$, with $\eps$ fixed sufficiently
small. We shall use the Schwartz function
\begin{align}
 q_{R,L}&:=\int_{|t|<\eps\lambda}\rho(t)(1+t/\lambda)^\delta
       \D_{\beta_{t/\lambda}}\big[\zeta((L/R)D_u)g\big]\dd t,\notag\\
 f_{R,L}&:=\chi(\Lop/R^2)q_{R,L} .\label{e027}
\end{align}
The dependence on $a$ will be indicated when necessary. We have
\begin{equation}\label{einp}
 \|q_{R,L}\|_p+\|f_{R,L}\|_p\lesssim\|a\|_p,\qquad
 \|q_{R,L}\|_\infty+\|f_{R,L}\|_\infty
        \lesssim L^{-Q/p}\|a\|_\infty .
\end{equation}
Both convolution operators in \eqref{e027} have uniformly bounded
kernel $L^1$ norms, and the dilation parameters lie in a compact
neighborhood of one. In particular, for $2<p<\infty$ and $\|a\|_\infty\lesssim1$, both
inputs have uniformly bounded $L^{p,1}$ norm. Their $L^1$ norms are
$O(L^{Q(1-1/p)})$, so this follows from
$\|v\|_{p,1}\lesssim_p\|v\|_1^{1/p}\|v\|_\infty^{1-1/p}$.
These bounds are independent of derivatives of $a$. Moreover,
\begin{equation}\label{e029}
 \supp q_{R,L}\subset\{(z,u)\mid 3L/2<|z|<5L/2\},
\end{equation}
since $\zeta((L/R)D_u)$ acts only on the central variable.

\begin{prop}\label{testp}
Let $x=(X,U)$, $|X|\le B$ and $|U|\le BL$ for a fixed $B>0$. As
$L\to\infty$, uniformly for $1\le R\le L$, one has
\begin{align}
 B_R^\delta f_{R,L}(x)
 &=L^{-Q/p}\lambda^{\alpha-\delta}
       \int_{W_0} e^{\ii\lambda(S(w\dil_{1/L}x)-S(w))}
          a(w)\big(a_0(w)+e_{R,L}(w,x)\big)\dd w ,
 \label{test}\\
 \|e_{R,L}(\cdot,x)\|_{C^l(W_0)}&\lesssim_{B,l} L^{-1}\qquad(l\ge0).
 \notag
\end{align}
The error is independent of the amplitude $a$.
\end{prop}
\begin{proof}
The identity $\Lop\D_\beta=\beta^2\D_\beta\Lop$ implies
\[
 (1+h)^\delta B_R^\delta\chi(\Lop/R^2)\D_{\beta_h}
 =\D_{\beta_h}(1+h-\Lop/R^2)_+^\delta
           \chi\big(\Lop/((1+h)R^2)\big).
\]
By the dilation formula \eqref{kdil}, the central Fourier cutoff
in \eqref{e027} satisfies
\[
 L^Q K_{F(\Lop/R^2)\zeta((L/R)D_u)}(\dil_L v)
     = K_{F(\Lop/\lambda^2)\zeta(D_u/\lambda)}(v).
\]
Indeed $D_u$ has homogeneous degree two, so $(L/R)L^{-2}=1/\lambda$.
Changing variables $y=\dil_L(w^{-1})$ in the convolution formula
now gives the left hand side of \eqref{test} as
\begin{equation}\label{test2}
 L^{-Q/p}\int_{W_0} e^{-\ii\lambda S(w)}a(w)
 \int_{|t|<\eps\lambda}\rho(t)
       \widetilde K_\lambda^{t/\lambda}(v_{t/\lambda})\dd t\dd w ,
 \qquad v_h=w\dil_{\beta_h/L}x .
\end{equation}
For large $L$, $v_h\in W_1$ uniformly for $w\in W_0$, $|h|<\eps$
and the indicated $x$. Here $\widetilde K_\lambda^h$ differs from $K_\lambda^h$ only in that
$\chi(s)$ is replaced by $\chi(s/(1+h))$. The difference of the
multipliers in the $s$ variable,
\[
 [\chi(s/(1+h))-\chi(s)](1+h-s)_+^\delta ,
\]
is bounded in $C_c^\infty$ uniformly in $|h|<\eps$, since the bracket
vanishes on a fixed neighborhood of $1+h$. The horizontal component of
$v_h$ has length bounded below by one. By Hulanicki~\cite{Hul84} and dilation, the
difference of the kernels there is $O_M(\lambda^{-M})$ for all $M$,
with the same estimates for any fixed number of derivatives. The
central convolution preserves these estimates. Thus we may use
$K_\lambda^h$ in \eqref{test2}.

It remains to justify the use of the averaged kernel expansion
\eqref{asym} at points that depend on $t$. With $h$ held constant,
we expand $s\mapsto K_\lambda^h(v_s)$ at $s=0$ up to order $J-1$
and evaluate at $s=h=t/\lambda$.
In coordinates,
\[
 v_s=\big(z+\beta_s X/L,\,
 u+\beta_s[z,X]/(2L)+\beta_s^2 U/L^2\big),\qquad w=(z,u).
\]
All positive order $s$ derivatives are $O_B(L^{-1})$ in every fixed
$C^l$ norm in $w$. Thus the $j$th Taylor term, for $j\ge1$, contributes
a finite linear combination of expressions of the form
\begin{equation}\label{e033}
 \lambda^{-j} c_{j,\nu}(w,x)
 \left.\partial_v^\nu
  \int_{|t|<\eps\lambda}t^j\rho(t)K_\lambda^{t/\lambda}(v)\dd t
 \right|_{v=v_0},
 \quad 1\le|\nu|\le j,\quad
 \|c_{j,\nu}\|_{C^l}\lesssim_{B,j,l}L^{-|\nu|}.
\end{equation}
Conjugating $\partial_v^\nu$ by $e^{\ii\lambda S}$ gives a differential
operator whose coefficients are $O_{C^l}(\lambda^{|\nu|})$ on $W_1$.
By Lemma~\ref{lmom}, after removing
$\lambda^{\alpha-\delta}e^{\ii\lambda S(v_0)}$, the $C^l$ norm of
\eqref{e033} is therefore
$O(\lambda^{|\nu|-j}L^{-|\nu|})=O(L^{-j})$, since $\lambda\ge L$.
No derivative falls on $a$ or on the edge of the multiplier.
For the integral remainder, \eqref{crude} and the chain rule give
\[
 \|\partial_s^J K_\lambda^h(v_s)\|_{C^l(W_0)}
 \lesssim_{J,l,B}\lambda^{Q+l}(\lambda/L)^J ,
\]
since $\lambda/L\ge1$. Multiplication by $|t/\lambda|^J$ and
integration against $|\rho(t)|$ give $O(\lambda^{Q+l}L^{-J})$.
After removing the same oscillation and power, this is bounded by
$C\lambda^{Q+2l+\delta-\alpha}L^{-J}$.
Since $L\le\lambda\le L^2$, it suffices to take
$J>2(Q+2l+\delta-\alpha)+1$. The term of order zero is exactly the truncated
moment in \eqref{asym} at $v_0=w\dil_{1/L}x$. Finally
$a_0(v_0)=a_0(w)+O_{C^l}(L^{-1})$. This proves \eqref{test}.
\end{proof}

In the construction of angular test functions we will also use
the Taylor expansion
\begin{equation}\label{e034}
 \lambda\big(S(w\dil_{1/L}x)-S(w)\big)
      =R\omega(w)\cdot X+O_{C^l}\big((R/L)(|X|^2+|U|)\big).
\end{equation}
Indeed, the derivative of $S(w(tX,0))$ at $t=0$ is
$\omega(w)\cdot X$, and the central increment is $U/L^2$.
The norm in \eqref{e034} is again taken with respect to $w$.

\section{Necessary conditions for boundedness}\label{snec}

We apply the asymptotic formula \eqref{test} in
Proposition~\ref{testp} to prove Theorem~\ref{fixed}, and then
deduce the necessary regularity conditions in Corollary~\ref{cmult}.
Throughout this section $2<p<\infty$.

\subsection{Order zero and the Euclidean necessary condition}
We first exclude order zero by transplantation to the Euclidean
ball multiplier.
If $B_1^0$ were of restricted weak type, interpolation with the
$L^2$ bound and dilation would give uniform strong bounds on
$L^q$ for any $2<q<p$. On the nonnegative half-line set
\[
 F_\epsilon(v)=\epsilon^{-1}\int_{1-\epsilon}^1
                  \one_{[0,t)}(v)\dd t,\qquad 0<\epsilon<1/2 ,
\]
and extend continuously with compact support to $\R$.
The same bounds hold for $F_\epsilon(r\Lop)$ for all $r>0$.
Under ordinary isotropic dilations at the identity the local model
of order two is $-\Delta_z\otimes I$, essentially self-adjoint on
$C_c^\infty(\R^{m+k})$. Martini's transplantation theorem
\cite[Theorem~5.2, (22)]{Mar17} therefore gives uniform $L^q$
bounds for $F_\epsilon(-\Delta_z)$ by testing on products.
As $\epsilon\downarrow0$, $L^2$ convergence and Fatou give
the ball multiplier bound on $\R^m$, contradicting
Fefferman~\cite{Fef71} since $m\ge2$. The averaging ensures the
continuity required by the transplantation theorem.

For the second inequality $\delta\ge\gamma_d(p)$ in \eqref{eobs},
we take $R=1$ and choose $a$ so that $aa_0$ is nonnegative
and nonzero. On $|X|\le c$, $|U|\le cL$ the right hand
side of \eqref{e034} is $O(c)$. Taking $c$ small and then $L$ large,
we obtain from \eqref{test}
\[
 |B_1^\delta f_{1,L}(X,U)|\gtrsim L^{\alpha-\delta-Q/p}.
\]
The measure of this set is comparable to $L^k$, while
$\|f_{1,L}\|_{p,1}\lesssim1$ by \eqref{einp}. Consequently,
$\alpha-\delta-Q/p+k/p\le0$, which is equivalent to
$\delta\ge\gamma_d(p)$ in \eqref{eobs}.

\subsection{Estimates on a single angular cap}
To obtain the other necessary condition in \eqref{eobs}, involving
$A(p)$, we use stationary phase in the angular integral \eqref{test}.
We take $L=R$ and let $\Omega$ be a spherical cap in a fixed small open
subset of the angular patch of $W_0$. Let $b_2\ge0$ be smooth,
compactly supported in the $(\sigma,\theta)$ patch of $W_0$ and nonzero.
Let $\varphi_\Omega$ be a smooth function supported in $\Omega$, taking
values in $[0,1]$ and equal to one on the concentric half cap. We use
the amplitude
\begin{equation}\label{e036}
 a(w):=a_0(w)^{-1}b_2(\sigma,\theta)\varphi_\Omega(\omega)
                           e^{-\ii R\omega\cdot b_\Omega},
\end{equation}
where $b_\Omega\in\R^m$ is a small translation.

We choose $c>0$ sufficiently small and consider
$|X|,|b_\Omega|\le c$, $|U|\le c^2$ and $X=b_\Omega+t\omega'$,
where $t$ belongs to a compact
subinterval of $(0,c)$ and $\omega'$ to the concentric quarter cap.
Under these conditions we claim that
\begin{equation}\label{tube}
 |B_R^\delta f_{R,R,\Omega}(X,U)|\gtrsim
       R^{2(\alpha-\delta)-Q/p-(m-1)/2}
       = R^{2(A(p)-\delta)} .
\end{equation}
The interval for $t$ is chosen independently of the cap.
The implicit constant is uniform in the cap. The threshold for $R$
may depend on the cap. We take the angular patch of diameter less
than $\pi/2$. Indeed, by \eqref{test} and \eqref{e034}, after
dividing by $R^{2(\alpha-\delta)-Q/p}$ we are left with an integral
\[
  \int_{\ang^{m-1}} e^{\ii Rt\omega\cdot\omega'}
                \varphi_\Omega(\omega) b_R(\omega,x)\dd\omega .
\]
Here $b_R$ is the integral in $(\sigma,\theta)$ of $b_2$ times the
positive density in \eqref{e020}, multiplied by
$(1+O_{C^l}(R^{-1}))\exp(\ii O_{C^l}(c^2))$ for each fixed $l$.
Hence $\operatorname{Re} b_R$ is bounded below by a positive constant
and all its derivatives of fixed order in $\omega$ are bounded.
The phase has just one critical point on the support, namely $\omega'$,
where the Hessian is $-tI$. The integral equals
\[
 e^{\ii Rt-\ii\pi(m-1)/4}\left(\frac{2\pi}{Rt}\right)^{(m-1)/2}
      \big(b_R(\omega',x)+O_\Omega(R^{-1})\big).
\]
This proves \eqref{tube}. The use of a fixed cap followed by $R\to\infty$
will be important below.

The norms of $B_R^\delta$ from $L^{p,1}$ to $L^{p,\infty}$ are
independent of $R$ by dilation. In view of \eqref{einp}, this
already proves $\delta\ge A(p)$. On $\HH^1$, for $p=3$, $\delta=1/24$,
\eqref{tube} gives growth $R^{1/12}$ on a fixed set of positive measure.

\subsection{The endpoint via Kakeya sets}
The single-cap estimate \eqref{tube} leaves the equality
$\delta=A(p)$ unresolved. We construct a collection of disjoint
angular caps whose associated sets in physical space have small union
and large multiplicity. Throughout this subsection we assume $0\le\delta\le A(p)$. For finitely many disjoint caps we consider the test functions in \eqref{e036} at the same $R$, with arbitrary signs.
The signed sum of the amplitudes is bounded on a fixed compact set,
uniformly in the configuration, by disjointness. Hence, writing $q_\Omega$
and $f_\Omega$ for the functions in \eqref{e027}, we get
\begin{equation}\label{input}
 \Big\|\sum_{\Omega}\pm q_\Omega\Big\|_{p,1}
 +\Big\|\sum_{\Omega}\pm f_\Omega\Big\|_{p,1}\lesssim 1,
 \qquad
 \Big\|\sum_{\Omega}\pm f_\Omega\Big\|_\infty\lesssim R^{-Q/p}.
\end{equation}

Following the Kakeya argument of Fefferman~\cite{Fef71}, we let
$M\gg1$ be an integer and set $\tau=2^{-M}$. By Keich~\cite[Lemma~1, (5)]{Kei99}
there is a fixed compact planar Kakeya set $K_0$ with
$|(K_0)_\tau|\lesssim M^{-1}$, where the subscript denotes the
$\tau$-neighborhood. The set $K=K_0\times[-1,1]^{m-2}$ contains
a unit segment in every direction in $V$, since the projection of
a unit segment onto the first two coordinates has length at most one.
Also $|K_\tau|\lesssim M^{-1}$.

We choose $0<\kappa<c/2$ so that $\kappa K$ lies in the ball
of radius $c/2$. In a smaller angular patch, independent of $M$,
we take a maximal $\tau$-separated family of directions $\omega_\Omega$
and caps $\Omega$ of radius $\tau/4$ centered at them. For each
direction let $b_\Omega$ be the initial point of a segment of
length $\kappa$ in $\kappa K$ pointing in that direction.
Let $T_\Omega$ denote the set in \eqref{tube} with
$\kappa/4\le t\le\kappa/2$ and $|U|\le c^2$. Its horizontal
projection lies in $(\kappa K)_{\kappa\tau}$, so the union of
the $T_\Omega$ has measure $O(M^{-1})$.
Their volumes are comparable to $\tau^{m-1}$ and their number is
comparable to $\tau^{-(m-1)}$. Hence, with $H:=\sum_\Omega\one_{T_\Omega}$,
\[
 \int H\gtrsim 1,\qquad |\{H>0\}|\lesssim 1/M.
\]
There are an integer $h\ge1$ and $E=\{H\ge h\}$ such that
\begin{equation}\label{large}
 h^{p/2}|E|\gtrsim_p M^{p/2-1}.
\end{equation}
Indeed, integrating the distribution function of $H$ gives
\[
 1\lesssim\int H\lesssim_p |\{H>0\}|^{1-2/p}
     \max_{n\in\mathbb N,\ n\ge1}n|\{H\ge n\}|^{2/p}.
\]
We take $h$ to attain the maximum. The assumption $p>2$
is used in this distribution function estimate.

After the choice of the finite family of caps, we take $R$ above
all the corresponding thresholds in \eqref{tube}. We assign
independent random signs to the summands in \eqref{input}. At each point of $E$ the squared output has
expectation at least $c_1 h$ by \eqref{tube}. Its second moment is at
most a constant times the square of this expectation by the fourth
moment inequality for random signs. Hence for some fixed signs the
modulus exceeds $c_2\sqrt h$ on a subset of $E$ of measure at least
$c_3|E|$, by the Paley--Zygmund inequality and integration.

Consequently, for each sufficiently large $R$, there is
$F_R=\sum_\Omega\pm f_\Omega$ such that
\begin{equation}\label{peaks}
 |\{x\in E\mid |B_R^\delta F_R(x)|\ge c_2\sqrt h\}|
      \ge c_3|E|.
\end{equation}
It follows that
\[
 \|B_R^\delta F_R\|_{p,\infty}\gtrsim
       \sqrt h\,|E|^{1/p}\gtrsim M^{1/2-1/p}.
\]
Letting $M\to\infty$ and using \eqref{input} finishes the proof of
Theorem~\ref{fixed}.\hfill$\square$

\subsection{Spectral multipliers and Stein's square function}
We prove Corollary~\ref{cmult} by applying the preceding
construction to smooth spectral multipliers. The proof of the assertion
for Stein's square function then follows from a scalar integral representation.

For a fixed nonzero $\eta\in C_c^\infty((0,\infty))$ and
$\supp F\subset(1/2,2)$ we have
$\sup_{t>0}\|\eta F(t\cdot)\|_{H^s}\lesssim_\eta\|F\|_{H^s}$
since only a compact set of dilations contributes. Thus the
scale-invariant strong estimate in \cite[Section~1.2]{Nie25}
would imply \eqref{band}.

\begin{proof}
Suppose first that \eqref{band} holds. Duality applied to $\overline F$
gives the same estimate at $p'$. Real interpolation of Lorentz spaces (Bergh and L\"ofstr\"om~\cite[Theorem~5.3.1]{BL76}) at parameter $1/2$ with fine index $2$ gives the $L^2$ bound. The spectrum of
$\Lop$ is $[0,\infty)$ by homogeneity and nontriviality, so
$\|F\|_\infty\lesssim\|F\|_{H^s}$. The sharp one-dimensional Sobolev
embedding forces $s>1/2$ even on this fixed interval. For example,
$\sum_{j=1}^J\phi(2^j(v-1))$, with $\phi\in C_c^\infty((-1/4,1/4))$
and $\phi(0)=1$, has value $J$ at $1$ and $H^{1/2}$ norm
$O(\sqrt J)$, since the absolute inner products in $H^{1/2}$ are
$O(2^{-|j-l|})$ by Fourier scaling.

We use the function $G_0$ introduced in the proof of
Lemma~\ref{lmom}, now with $\delta=0$, and set
\[
 F_\lambda(v):=\lambda^{1/2-s}\chi(v)G_0(\lambda(1-v)).
\]
By scaling, $\sup_{\lambda\ge1}\|F_\lambda\|_{H^s}<\infty$.
Consequently \eqref{band} applies uniformly to
$F_\lambda(\Lop/R^2)$ by dilation. Test this operator on
$\zeta((L/R)D_u)g$ with $g$ as in \eqref{e026}. The kernel after
rescaling is exactly $\lambda^{1/2-s}$ times the left hand side of
\eqref{asym} for $j=\delta=0$. Hence \eqref{test} holds with
$\delta$ replaced by $s-1/2$. The leading amplitude is the one for order zero in
Lemma~\ref{lmom}. There is no moving observation point. Disjointness of the angular supports and the central convolution
bound yield the estimates for the test functions.
Taking $R=1$ as at the beginning of this section gives
$s-1/2\ge\gamma_d(p)$. Taking $L=R$ in \eqref{tube} gives the power
$2(A(p)+1/2-s)$ of $R$. If this is nonnegative, the same signed sums
as in \eqref{peaks} contradict \eqref{band}. This proves \eqref{e012}
under the multiplier hypothesis.

This also disproves qualitative sufficiency in the indicated gap.
For $s>1/2$, fix a compact interval $I\subset(1/2,2)$ containing
$\supp\chi$ in its interior. If every $H^s$ multiplier supported
in $I$ gave a bounded $L^p$ operator, the closed graph theorem
would give a uniform bound on this closed subspace of $H^s$.
Indeed convergence in $H^s$ gives uniform convergence and hence
$L^2$ operator convergence, identifying any $L^p$ operator limit
on $L^2\cap L^p$. This contradicts the family $F_\lambda$ whenever
$s\le A(p)+1/2$ and $A(p)\ge0$.

For completeness we recall the reduction of spectral multipliers to
Stein's square function (compare Singh~\cite[Section~4.1]{Sin26}). Let
$K(t):=(1-e^{-t})_+^s$. Then $K'\in L^1(\R)$ and the beta integral gives
\[
 \wh{K'}(\xi)=
 \frac{\Gamma(1+s)\Gamma(1+\ii\xi)}{\Gamma(1+s+\ii\xi)},\qquad
 |\wh{K'}(\xi)|\sim_s(1+|\xi|)^{-s}.
\]
Thus for each $F$ in \eqref{band} we can write
\[
 F(e^v)=\int_\R h(t)K'(t-v)\dd t,\qquad
 \|h\|_2\lesssim_s\|F(e^\cdot)\|_{H^s}\lesssim_s\|F\|_{H^s}.
\]
Indeed divide the Fourier transform of $F(e^\cdot)$ by $\wh{K'}(-\xi)$.
This gives a Schwartz function $h$ by Stirling's formula with
derivatives. The last norm inequality follows from the fixed support
and the smooth change of variables, by interpolation from integer orders.
To justify the pointwise formula also for $s\le1/2$, we consider
$f\in\Sch(G)$ and an integer $a>Q/4$. Evaluation of
$(1+\Lop)^{-a}$ at $x$ is represented by an $L^2$ vector $h_x$
by Section~\ref{sosc}. If $E_{\Lop}$ is the spectral resolution, then
\[
 \nu_x(I)=\langle E_{\Lop}(I)(1+\Lop)^a f,h_x\rangle
\]
defines a finite complex measure. For bounded Borel multipliers,
integration against $\nu_x$ gives the continuous representative
of the output at $x$. In particular
\[
 B_{e^{t/2}}^s f(x)=\nu_x(\{0\})+
       \int_{(0,\infty)} K(t-\log v)\dd\nu_x(v).
\]
Since $K'\in L^1$, Fubini gives absolute continuity in $t$
and identifies the derivative by replacing $K$ with $K'$.
Applying the scalar representation and Cauchy--Schwarz gives
\[
 |F(\Lop)f(x)|=
 \left|\int_\R h(t)\,\partial_t B_{e^{t/2}}^s f(x)\dd t\right|
 \le 2^{-1/2}\|h\|_2\,\mathcal G_s f(x).
\]
The factor comes from $t=2\log r$. Thus the square function bound
implies \eqref{band} on Schwartz functions, and hence, by density, on the stated domain. This completes
the proof of Corollary~\ref{cmult}.
\end{proof}

\section{Divergence almost everywhere}\label{sdiv}

We use the lower bounds in Section~\ref{snec} to construct a
single function with divergence almost everywhere. The two possible
positive thresholds are attained by distant annuli and by configurations
of angular caps, respectively. Let $(\bx_i)$ be increasing compact boxes
exhausting $G$. We select
radii $R_j$ successively, with $R_{j+1}\ge4R_j$, from any given
sequence tending to infinity. In both constructions the summands
$f_j\in\Sch(G)$ have spectral support in $[R_j^2/2,2R_j^2]$.
For $T\ge4R_j$ we have
\begin{equation}\label{past}
 \|B_T^\delta f_j\|_\infty\le C_\delta\|f_j\|_\infty .
\end{equation}
Indeed, we choose $\widetilde\chi\in C_c^\infty((1/4,4))$ equal to one on
$[1/2,2]$. The profiles
$\widetilde\chi(v)(1-(R_j/T)^2v)_+^\delta$ form a bounded family
in $C_c^\infty$, so Hulanicki's theorem gives uniform kernel $L^1$
bounds after dilation. We impose
\[
 \|f_j\|_\infty\le \epsilon_j:=2^{-j}/(1+C_\delta).
\]
Thus at $R_j$ the accumulated contribution of all preceding terms
is at most one and all later terms vanish. The series converges
uniformly in $C_0(G)$. Applying a smooth compact spectral cutoff
to the sum leaves only finitely many Schwartz terms, by uniform
convergence and the integrability of its kernel. This justifies the
definition in Theorem~\ref{main}(i) throughout the construction.

\subsection{The case of distant annuli}
We first use the configuration of Section~\ref{sosc} at a single
radius to obtain divergence associated with the index $C(p)$.
Suppose $\delta\le C(p)$. For a given $R\ge1$ and box $\bx_i$,
we choose $a$ so that $aa_0$ is nonnegative and nonzero, and
$\omega$ lies in a sufficiently small cap about $\omega_0$
on its support. In particular
$R|(\omega-\omega_0)\cdot X|\le1/10$ for $x=(X,U)\in\bx_i$.
By \eqref{test} and \eqref{e034}, for all sufficiently large $L$,
\begin{equation}\label{e043}
 \op{Re}\big(e^{-\ii R\omega_0\cdot X}B_R^\delta f_{R,L}(x)\big)
 \ge c_{R,i}L^{C(p)-\delta}\qquad(x\in\bx_i).
\end{equation}
We choose $M$ values of $L$ increasing by factors of at least four. By
\eqref{e029} the corresponding $q_{R,L}$ have disjoint supports.
Since the same $\chi(\Lop/R^2)$ acts on the sum, \eqref{einp}
gives
\[
 \left\|\sum_L f_{R,L}\right\|_p\lesssim M^{1/p},\qquad
 \left\|\sum_L f_{R,L}\right\|_\infty\lesssim1 .
\]
The aligned outputs in \eqref{e043} add up to at least $c_{R,i}M$,
also at $\delta=C(p)$. With $R=R_i$ we multiply the sum by
$M^{-\theta}$ for some $1/p<\theta<1$. For $M$ sufficiently large
the $L^p$ norm is at most $2^{-i}$, the supremum norm at most
$\epsilon_i$, and the output exceeds $i+1$ in modulus on $\bx_i$.
The partial sums through $i$ have uniformly bounded $L^p$ norm
and output of modulus at least $i$ on $\bx_i$ at radius $R_i$,
by \eqref{past}. This proves failure of the local estimate and
divergence in modulus at every point along the selected
subsequence, including the case $p=\infty$ since
$C(\infty)>A(\infty)$.

\subsection{Configurations of angular caps}
The remaining range is governed by the angular lower bound in
\eqref{peaks}. We will use several radii and translate the associated
functions so that the corresponding sets of large values cover almost
all of each prescribed compact box.
Suppose $0\le\delta\le A(p)$, $2<p<\infty$. We take $L=R$ as in the construction of angular caps, and use \eqref{peaks} at
several different frequencies.

For a given $i$ we use a configuration as in Section~\ref{snec}. All
the sets $E$ lie in a fixed compact set $K$ independent of $M$.
For any measurable $H\subset\bx_i$ and any large-value set $E_R$
on the left hand side of \eqref{peaks}, unimodularity gives
\[
 \int_{\bx_i K^{-1}} |H\cap y E_R|\dd y=|H|\,|E_R|.
\]
Thus some left translate covers a fraction at least $c_i|E|$ of $H$,
with $c_i>0$ independent of $M$ and $R$. At each step we choose a new, arbitrarily large $R$ and
signs as in \eqref{peaks}. By left invariance the test function
can then be translated to achieve this proportion. Applying this procedure to the
uncovered set and using $(1-c_i|E|)^n\le\exp(-nc_i|E|)$, we cover
$\bx_i$ up to measure $2^{-i}$ with at most $C_i/|E|$ tests.

Each test function in block $i$ is multiplied by
$\beta_i=(i+2)/(c_2\sqrt h)$. In view of \eqref{input} and
\eqref{large}, the sum of the $p$th powers of the corresponding
$L^p$ norms is at most
\begin{equation}\label{eblok}
 C_{i,p}\frac{(i+2)^p}{|E|h^{p/2}}
 \lesssim_{i,p}(i+2)^p M^{1-p/2}.
\end{equation}
We choose $M$ so that the bound in \eqref{eblok} is at most $2^{-ip}$. The covering
argument permits each successive radius to be as large as needed.

We index the translated and rescaled test functions by $f_j$.
To establish convergence of the sum in $L^p$, we start with
$K_0'=\varnothing$ and proceed inductively. Before choosing the
signs and translation at the $j$th step, we take $R_j$ large
enough that
\[
 \|f_j\|_\infty\le\epsilon_j,\qquad
 \|\one_{K_{j-1}'}f_j\|_p\le 2^{-j}.
\]
This is possible since $K_{j-1}'$ is compact, $p<\infty$ and
$\|f_j\|_\infty\lesssim\beta_i R_j^{-Q/p}$ uniformly in those choices.
Once the test function is chosen, there is a compact
$K_j'\supset K_{j-1}'$
with $\|\one_{G\setminus K_j'}f_j\|_p\le2^{-j}$.
The restrictions to $K_j'\setminus K_{j-1}'$ have disjoint supports,
so their sum converges in $L^p$ by \eqref{eblok}. The errors
are absolutely summable there.

On the covered part of $\bx_i$ one test has output at least $i+2$.
By \eqref{past} the maximum for the sum over the radii in block $i$
is at least $i+1$ there. The measures of the uncovered sets are
summable, so Borel--Cantelli proves \eqref{div}. The same lower
bounds hold for finite partial sums through block $i$. In particular
\eqref{max} fails already on Schwartz inputs on any bounded set
of positive measure in the range of Theorem~\ref{main}(i).
\hfill$\square$

\begin{rem}
The almost everywhere divergence example may be taken real-valued.
The means commute with conjugation. At each point of divergence there is a subsequence along which
the moduli tend to infinity and the phases converge. For every rotation except possibly one
modulo $\pi$, the real parts of the rotated outputs are unbounded
in modulus. Fubini on the exhausting boxes now gives one angle
$\vartheta$ for which $\operatorname{Re}(e^{\ii\vartheta} f)$
works almost everywhere. Smooth spectral localizations of this
function are still Schwartz.
\end{rem}

\section{Local estimates for spectral projections}\label{strac}

To pass from the lower bounds to the sufficient condition we need
estimates for the mass of spectral projections in a fixed box.
These estimates hold on any step-two group. The M\'etivier
hypothesis is needed only in the subsequent localization argument.

\subsection{Local mass of a fiber spectral projection}
We begin with the magnetic Schr\"odinger operators in \eqref{mag}.
Throughout the local estimates we use the box $\bx=\{(z,u)\mid |z|\le1,\ |u|\le1\}$
and the magnetic momentum $\Pi$ from \eqref{mag}. Since
$\ii[\Pi_j,\Pi_l]=-(J_\mu)_{jl}$, we have
\[
 |(J_\mu)_{jl}|\|v\|_2^2\le
 \|\Pi_jv\|_2^2+\|\Pi_lv\|_2^2.
\]
Injectivity of $\mu\mapsto J_\mu$ therefore gives
$H_\mu\ge c|\mu|I$. The next estimate treats a whole spectral
interval at once.

\begin{lem}\label{lclu}
Let $\mu\ne0$, $R\ge1$, $E\sim R^2$ and $L\ge0$. If $\mathsf P$ is a spectral
projection of $H_\mu$ supported where $\lambda\sim R^2$ and
$|\lambda-E|\le L$, then for each fixed $B>0$,
\[
 \|\one_{\{|z|\le B\}}\mathsf P\|_{2\to2}^2
 \lesssim_B \min\{1,(|\mu|+L)/R\}.
\]
\end{lem}
\begin{proof}
For $v=\mathsf P v$, the integrations by parts below are justified first
on $\Sch(\R^m)$ and extend by graph-norm approximation to
$\operatorname{Dom}(H_\mu)$. Here we use the core property of $H_\mu$ in \eqref{mag}. Graph convergence
implies convergence of $\Pi v$ in $L^2$ by the energy identity.
In particular the commutator below is interpreted as a quadratic
form pairing $H_\mu v$ with the first-order expression $Tv$
defined below.

We have $\|\Pi v\|_2\lesssim R\|v\|_2$ and
$\|(H_\mu-E)v\|_2\le L\|v\|_2$. For $M\ge1$ we introduce
\[
 \phi:=(M^2+|z|^2)^{1/2},\qquad w:=M^2\phi^{-3},\qquad
 T:=(\Pi\cdot\nabla\phi+\nabla\phi\cdot\Pi)/2 .
\]
Then $\nabla^2\phi\ge w I$, $|\nabla\phi|\le1$ and
$|\Delta^2\phi|+|\Delta w|\lesssim M^{-2}w$.
In particular $\|Tv\|_2\lesssim R\|v\|_2$, so the absolute value of
$\langle \ii[H_\mu,T]v,v\rangle$ is at most
$2\|(H_\mu-E)v\|_2\|Tv\|_2\lesssim LR\|v\|_2^2$.
Commuting $\Pi_j$ past $\partial_l\phi$ gives
\[
 \langle \ii[H_\mu,T]v,v\rangle
 =2\int\langle (\nabla^2\phi)\Pi v,\Pi v\rangle
 -\tfrac12\int(\Delta^2\phi)|v|^2+\mathcal E,
 \qquad |\mathcal E|\lesssim |\mu|R\|v\|_2^2 .
\]
In fact $\mathcal E=-2\operatorname{Re}\sum_j
\langle (J_\mu\nabla\phi)_j v,\Pi_j v\rangle$ by the constant
commutator identity above. This is the only magnetic error.
Integration by parts gives
\[
 \int w|\Pi v|^2
 =E\int w|v|^2+\tfrac12\int(\Delta w)|v|^2
  +\operatorname{Re}\langle (H_\mu-E)v,wv\rangle .
\]
The last term is $O(L\|v\|_2^2)$. Choosing $M$ large enough to absorb
the terms in $M^{-2}\int w|v|^2$ yields
$R^2\int w|v|^2\lesssim (|\mu|+L)R\|v\|_2^2$.
The desired estimate follows from the positive lower bound of
$w$ on the ball and the contraction bound for $\mathsf P$.
\end{proof}

\subsection{Joint spectral projection estimates}
We now pass from a spectral interval of a single fiber to
joint spectral windows of $\Lop$ and $D_u$. Let $N\ge8$,
$1\le R\le N$, $r=N/R$ and $1\le s\le4$.
Let $P$ be the joint spectral projection of $(\mathcal L,D_u)$ given by
\begin{equation}\label{ewin}
 \mathcal L\sim R^2,\qquad |\mathcal L-sR^2|\le C_0 R/r
\end{equation}
and one of the central restrictions below. All comparison constants
are independent of $N,R,a,s$. For the three central frequency ranges
we define
\begin{equation}\label{theta}
 \Theta:=
 \begin{cases}
 r^{-1}\min\{1,(R/r)^k\} & \text{if } |D_u|\lesssim R/r,\\
 r^{-1}\min\{1,(R/a)^k\} & \text{if } |D_u|\sim R/a,\quad 1\le a\le r,\\
 \min\{1,(ar)^{-1}\} & \text{if } |D_u|\sim R/a,\quad 0<a<1 .
 \end{cases}
\end{equation}
\begin{lem}\label{ltrac}
For $P$ as in \eqref{ewin}, uniformly in $s$,
$\|\one_{\mathcal B}P\|_{2\to2}^2\lesssim\Theta$, where $\Theta$
is specified in \eqref{theta}. The same estimate holds for
subprojections of $P$.
\end{lem}
\begin{proof}
By duality it suffices to bound $\|Pg\|_2^2$ for smooth $g$ supported
in $\mathcal B$. With norms in $z$ put
$F(\mu)=\|\widehat g(\cdot,\mu)\|_2^2+
\|\nabla_\mu\widehat g(\cdot,\mu)\|_2^2$.
Plancherel and Cauchy--Schwarz on the central support yield
\begin{equation}\label{emass}
 \|F\|_1+\|F\|_\infty\lesssim\|g\|_2^2.
\end{equation}
We denote the fiber of $P$ by $P_\mu$. For $0<|\mu|\lesssim R/r$,
we obtain from Lemma~\ref{lclu}, with $L=C_0R/r$,
$\|P_\mu\widehat g(\cdot,\mu)\|_2^2\lesssim r^{-1} F(\mu)$.
Integrating and using \eqref{emass} proves the first bound.

On either annulus write $U=R/a$ and $\mu=t\omega$ with
$\omega\in\mathbb S^{k-1}$. Since $h:=\min\{1,a^{-2}\}\le U$,
we partition $[cU,CU]$ into intervals $I$ of length comparable
to $h$. For a given $\omega$, let $t_0$ be the midpoint of $I$.
The unitary change of variables is
\[
 D_t f(z)=(t/t_0)^{m/4} f((t/t_0)^{1/2}z),\qquad
 G_t=D_t^*\widehat g(\cdot,t\omega).
\]
These unitary dilations satisfy
$H_{t\omega}D_t=(t/t_0)D_t H_{t_0\omega}$.
Let $Q_t$ be the projection for $(t/t_0)H_{t_0\omega}$ onto the
window in \eqref{ewin}, so $\|P_{t\omega}\widehat g(\cdot,t\omega)\|_2
\le\|Q_tG_t\|_2$. The spectral theorem gives a positive operator
inequality
\begin{equation}\label{eocc}
 \int_I Q_t\,dt\ \le C\ell\,\mathsf P,
 \qquad \ell=\min\{h,1/(ar)\},
\end{equation}
where $\mathsf P$ projects $H_{t_0\omega}$ onto
$\lambda\sim R^2$, $|\lambda-sR^2|\le C U$.
Indeed an active scalar $\lambda$ must satisfy
\[
 |\lambda-sR^2|\lesssim R/r+R^2h/U\lesssim U,
\]
since $a\le r$ and $a^2 h\le1$. Its slope $\lambda/t_0\sim R^2/U$
limits the time spent in the window to $O(U/(Rr))=O(1/(ar))$.
This argument does not use a spectral gap.

With $t$ fixed, the interval Sobolev inequality applies to the
Hilbert-space-valued function $y\mapsto Q_tG_y$ on $I$,
evaluated at $y=t$.
Integration in $t$ followed by \eqref{eocc} gives
\begin{align*}
 \int_I\|Q_tG_t\|_2^2\,dt
 &\lesssim h^{-1}\int_I\int_I
   \big(\|Q_tG_y\|_2^2+h^2\|Q_tG'_y\|_2^2\big)\,dy\,dt\\
 &\lesssim \frac{\ell}{h}\int_I
   \big(\|\mathsf P G_y\|_2^2+h^2\|\mathsf P G'_y\|_2^2\big)\,dy .
\end{align*}
All $G_t$ are supported in a common ball. Hence, by
Lemma~\ref{lclu} and duality,
$\|\mathsf P G_t\|_2^2\lesssim\min\{1,1/a\} F(t\omega)$.
For the derivative estimate we use the generator
$\mathcal A=m/2+z\cdot\nabla_z$. Then
\[
 G'_t=D_t^*(\omega\cdot\nabla_\mu\widehat g)(\cdot,t\omega)
          -(2t)^{-1} \mathcal A G_t .
\]
By integration by parts $\mathcal A$ is skew-symmetric on Schwartz functions.
For $v=\mathsf P v$, by the core argument above, $\|\one_{\{|z|\le B\}}\mathcal A v\|_2\lesssim_B R\|v\|_2$
since $z\cdot J_{t_0\omega}z=0$ and
$\|(-\ii\nabla_z+J_{t_0\omega}z/2)v\|_2\lesssim R\|v\|_2$.
Taking $B$ large enough to contain the supports of $G_t$ and
using skew-symmetry of $\mathcal A$, we obtain
\[
 \|\mathsf P \mathcal A G_t\|_2\le\|G_t\|_2
   \sup_{v=\mathsf P v,\ \|v\|_2\le1}
      \|\one_{\{|z|\le B\}}\mathcal A v\|_2\lesssim R\|G_t\|_2.
\]
Thus $\|\mathsf P G'_t\|_2^2\lesssim(1+a^2)F(t\omega)$.
As $h^2(1+a^2)\lesssim\min\{1,1/a\}$, summing over $I$ and integrating
in $\omega$ with $t^{k-1}\sim U^{k-1}$ gives
\[
 \|Pg\|_2^2\lesssim
 \frac{\ell}{h}\min\{1,1/a\}\int_{|\mu|\sim U}F(\mu)\dd\mu
 \lesssim \frac{\ell}{h}\min\{1,1/a\}\min\{1,U^k\}\|g\|_2^2 .
\]
For $1\le a\le r$ we have $\ell/h=a/r$. For $a<1$ we have
$\ell/h=\min\{1,(ar)^{-1}\}$ and $U\ge1$. This proves both bounds.
\end{proof}

\subsection{Weighted trace estimates and their sharpness}
By summing the local bounds \eqref{theta} over spatial scales,
we obtain weighted trace estimates that address the
dual trace problem of Horwich and Martini~\cite[(1.21) and p.~1072]{HM21}. We state the loss
explicitly.

\begin{cor}\label{wtr}
Let $1\le J\le N$, $N\ge8$, and let $\tau$ be fixed. Let $P$ be a
joint spectral projection supported where
\[
 \Lop\sim1,\qquad \big|\Lop+\tau|D_u|-1\big|\le 1/N,\qquad
 |D_u|\sim J^{-1}.
\]
For $J=N$ we also allow $|D_u|\lesssim N^{-1}$. Then for $0<\beta\le1$,
\[
 \|Pf\|_2^2\lesssim_{\beta,\tau}
 \left((JN)^{-\beta/2}
     +\one_{\{\beta=1\}}\frac{\log(2J)}{N}\right)
       \int_G |f(x)|^2(1+\rho_G(x))^\beta\,dx .
\]
\end{cor}
\begin{proof}
Upon dilation of a ball of radius $T$, $1\le T\le N$, to
unit size, we apply Lemma~\ref{ltrac} with $R=T$, $r=N/T$
and $a=J/T$. A fixed
enlargement of the output box changes only constants. For the shift,
the active scalar in \eqref{eocc} becomes
$(t/t_0)(\lambda+\tau t_0)$. Its slope is still comparable to
$R^2/U$ on the active set, and the cluster for $\lambda$ is enlarged
by at most $O_\tau(U)$. In the low central piece the shift is
$O_\tau(R/r)$. Thus
\[
 \|\one_{\{\rho_G\le T\}}P\|_{2\to2}^2\lesssim
 \begin{cases}
 T/N & 1\le T\le J,\\
 \min\{1,T^2/(JN)\} & J\le T\le N .
 \end{cases}
\]
For $T>N$ the contraction bound suffices. We multiply the
estimates by $T^{-\beta}$ and sum over dyadic $T\ge1$. Up to $J$ the sum is bounded by
$C_\beta J^{1-\beta}/N\le C_\beta(JN)^{-\beta/2}$ for $\beta<1$,
and by $C\log(2J)/N$ for $\beta=1$. The other scales sum to
$O_\beta((JN)^{-\beta/2})$ by splitting at $\sqrt{JN}$.
This estimates $(1+\rho_G)^{-\beta/2}P$ on $L^2$.
Taking adjoints proves the result.
\end{proof}

For groups of Heisenberg type we use the compatible norm on $Z^*$.
The decomposition in Section~\ref{sosc} gives the eigenvalues
$(2l+m/2)|\mu|$, $l\ge0$. The shifts in Horwich and Martini~\cite[(2.21), (6.2)]{HM21}
therefore correspond to $\tau=2\gamma$, $\gamma\in\{-1,0,1\}$.
Positive shifted coefficients are comparable to the original ones.
In particular the shifted window stays in $\Lop\sim1$,
as in \cite[Lemma~7.5]{HM21}. For their spectral width $1/N$
we take $J=\min(2^j,N)$ (and $J=N$ in
the last piece), since their Fourier variable is $\mu/(2\pi)$.
Thus the result applies to all their pieces, including the intermediate
range $3J_{1/N}/4<j<J_{1/N}$ in the question on p.~1072.
The finitely many widths with $N<8$ follow from contraction. At $\beta=1$ the logarithm can be
absorbed in any $N^\eps$ loss. In particular this gives (1.21)
of Horwich and Martini~\cite{HM21} at exponent one with the
loss convention following their estimate (1.14). We next show that, for the full low central frequency region,
the logarithmic factor is necessary.

For a constant $c>0$, we define the joint spectral projection
\begin{equation}\label{pn}
 P_N=\one_{[1-1/N,1]}(\Lop)\,\one_{[0,c/N]}(|D_u|).
\end{equation}
The following estimate determines the precise order of the
projection norm in this full low central frequency region.

\begin{prop}\label{wlow}
On any step-two Carnot group, for $N$ sufficiently large and
$0<\beta\le1$, the projection $P_N$ in \eqref{pn} satisfies
\begin{equation}\label{logs}
 \|(1+\rho_G)^{-\beta/2}P_N\|_{2\to2}^2
 \sim_{\beta,c}
 \begin{cases}
 N^{-\beta} & 0<\beta<1,\\
 N^{-1}\log N & \beta=1 .
 \end{cases}
\end{equation}
\end{prop}
\begin{proof}
The upper bound follows by duality from Corollary~\ref{wtr}
with $J=N$. To prove the reverse inequality, we take $z=(x,y)\in\R\times\R^{m-1}$ and
a Schwartz function $a$ on $\R^{m+k}$ of unit $L^2$ norm with
$a(0)\ne0$ and Fourier support in a sufficiently small ball
about zero. With $\lambda_N=(1-1/(2N))^{1/2}$ we define
\[
 f_N=N^{-(m+1)/4-7k/8} e^{\ii\lambda_N x}
       a(x/N,y/\sqrt N,u/N^{7/4}).
\]
Thus $\|f_N\|_2=1$. We choose $\psi\in C_c^\infty((0,1))$
equal to one on $[1/3,2/3]$. For $H_0=-\Delta_z$ we have
$\psi(N(1-H_0))f_N=f_N$ by Fourier support. Moreover
$v_N=\psi(N(1-\Lop))f_N$ satisfies $P_Nv_N=v_N$, since
$|\mu|\lesssim N^{-7/4}$ on the central support.

We claim that $\|v_N-f_N\|_2\lesssim N^{-1/4}$. Write
$D_z=-\ii\nabla_z$. In each fiber,
\[
 H_\mu-H_0=(J_\mu z)\cdot D_z+\tfrac14|J_\mu z|^2 .
\]
The first term generates rotations up to a scalar factor and commutes with $H_0$. Acting on
$f_N$ after central Fourier transform, it has total $L^2$ norm
$O(N^{-7/4}\sqrt N)$, since there is no $xD_x$ term and
$\|xD_y f_N\|_2+\|yD_x f_N\|_2=O(\sqrt N)$, while
$\|y_iD_{y_j} f_N\|_2=O(1)$.
Also $\||z|^2e^{-\ii sH_0} f_N\|_2\lesssim(N+|s|)^2$
by conjugating $z$ to $z+2sD_z$. Duhamel's formula on Schwartz
data and unitarity therefore give
\[
 \|(e^{-\ii Nt\Lop}-e^{-\ii NtH_0})f_N\|_2
 \lesssim N|t|\big(N^{-5/4}+N^{-7/2}N^2(1+|t|)^2\big).
\]
Integrating against $|\wh\psi(t)|$ proves the claim.

For a sufficiently small constant $c_1>0$, on the box
\[
 N^{7/8}\le x\le c_1N,\qquad |y|\le c_1\sqrt N,\qquad
 |u|\le c_1 N^{7/4}
\]
we have $1+\rho_G\sim x$ and the rescaled amplitude is bounded
away from zero. The weighted mass of $f_N$ there is at least
\[
 c_2N^{-1}\int_{N^{7/8}}^{c_1N}x^{-\beta}\dd x .
\]
The weighted squared norm of the error on this box is at most
$C N^{-1/2-7\beta/8}$. The integral with the prefactor is comparable to $N^{-\beta}$
if $\beta<1$ and to $N^{-1}\log N$ if $\beta=1$.
The reverse triangle inequality on the box and $\|v_N\|_2\lesssim1$
give the lower bounds.
\end{proof}

In particular, for small fixed $c$ the unshifted final projection
in \cite[(1.21)]{HM21} contains the range of $P_N$, since
$2\pi\Lop/|D_u|\gtrsim N/c$ there. By \eqref{logs} in Proposition~\ref{wlow}, the logarithm is
necessary on that piece. For $\beta>1$ the same test gives the lower bound
$N^{-1-7(\beta-1)/8}$, which also precludes $N^{-\beta+\eps}$
when $0<\eps<(\beta-1)/8$.

\section{Spatial localization and multiplier estimates}\label{sloc}

The local estimates for spectral projections are now combined
with spatial localization of the multiplier kernels. The localization
also yields the fixed-annulus multiplier bounds.
From this point on $G$ is of M\'etivier type. In particular,
\begin{equation}\label{e053}
 c|\mu|I\le A_\mu\le C|\mu|I,\qquad H_\mu\ge c|\mu|I.
\end{equation}
The first inequality follows by compactness of the unit sphere in $Z^*$.
The lower bound on $A_\mu$ in \eqref{e053} will imply decay in every horizontal
direction in the annular estimate below.

\subsection{Weighted kernel estimates}
We first consider multipliers supported near the boundary
of the spectral interval. We will localize the function to
coordinate boxes whose dimensions reflect the central frequency. For $\delta\ge0$ we use a real smooth
dyadic partition of $1-v>0$ near the singularity of
$(1-v)_+^\delta$.
Apart from a smooth low pass term, each summand is
$N^{-\delta}\psi(N(1-v))$ with $N\ge 8$ dyadic and
$\psi\in C_c^\infty((1/2,2))$ (a fixed finite family suffices).
One can take $\psi(t)=t^\delta\phi(t)$ on $t>0$, where
$\sum_{j\in\mathbb Z}\phi(2^jt)=1$ and $\phi$ has compact support
in $(1/2,2)$. This identity gives the prescribed value zero at
$v=1$ also when $\delta=0$, with all boundary pieces zero there.
For dyadic $R\ge1$ and $1\le s\le4$ we consider
\begin{equation}\label{ts}
 T_s:=\psi\big(N(1-\Lop/(sR^2))\big).
\end{equation}
For $1\le R\le N$, recall that $r=N/R$. We first split
the central frequencies smoothly at
$|\mu|\lesssim R/r$, then into dyadic annuli $|\mu|\sim R/a$,
$a=2^{-l}r$, $l\ge0$. There are $O(\log(2N))$ relevant terms because
$a\gtrsim R^{-1}$ by \eqref{e053}. We denote the central cutoff
by $\mathcal V$ and use $\Theta$ from \eqref{theta} for the
corresponding spectral projection. We have
\begin{equation}\label{lt}
 \Big\|\one_{\bx}\sup_{1\le s\le4}|\mathcal V T_s f|\Big\|_2
       \lesssim \Theta^{1/2}\|f\|_2.
\end{equation}
Indeed, the one-dimensional Sobolev inequality on intervals of
length $N^{-1}$ gives $\sup |F|^2\lesssim N\int |F|^2+
N^{-1}\int|F'|^2$ on $[1,4]$.
For either $\mathcal V T_s$ or $N^{-1}\mathcal V\partial_sT_s$, the output is supported in
\eqref{ewin}, so one can insert $\Theta$ in the squared local norm.
The integrated global squared norm of each family is
$O(N^{-1})\|f\|_2^2$ by the joint spectral theorem. Both symbols
are uniformly bounded and each fixed spectral value is active on
an interval of length $O(N^{-1})$. For $L^2$ inputs the same
estimates and Fubini give the absolutely continuous Sobolev
representative in $s$ almost everywhere, which agrees with the
representative obtained by a common smooth output cutoff.

For comparison, Niedorf~\cite[Proposition~6.1 and Lemma~7.2]{Nie25}
uses joint spectral localization and a first layer weighted Plancherel
estimate to obtain rapid decay outside suitable horizontal neighborhoods.
Here the application of \eqref{lt} requires a kernel estimate
at the relevant horizontal and central spatial scales.

\begin{lem}\label{loc}
Let $\eta>0$. For $1\le R\le N$ and output in $\bx$, one can replace
$f$ in \eqref{lt} by its restriction to a box of volume at most
$C N^{\eta Q}$ times
\[
  r^Q \quad\text{for the low central cutoff},\qquad
  (1+a)^m(1+ar)^k \quad\text{on an annulus}.
\]
For all $R>N$ the unrestricted operators $T_s$ admit the same
replacement with a single ball $\{\rho_G\le C N^\eta\}$.
In each case the discarded output on $\bx$ is bounded pointwise,
uniformly in the indicated parameters, by
$C_{\eta,H}N^{-H}\|f\|_p$ for every $H>0$.
\end{lem}
\begin{proof}
We extend $r=N/R$ to $R>N$, and set $a=r$ in both the low
central frequency case and the unrestricted case. In the latter
case $\mathcal V=I$.
We show that for each nonnegative integer $M$,
\begin{equation}\label{ann}
 \big\|(1+|z|/a+|u|/(ar))^M K_{\mathcal V T_s}\big\|_2
       \lesssim_M R^{Q/2}.
\end{equation}
We dilate to spectral scale one, writing $z'=Rz$, $u'=R^2u$
and $B=1/(Ra)$. The weight in the new variables becomes
$1+B|z'|+B|u'|/N$. We omit the primes in the estimates at
this scale.
On an annulus $|\mu|\sim B$ and $1/N\le B\lesssim1$.
In the two other cases $B=1/N$. For the unrestricted operator
we may insert a fixed smooth central cutoff supported in $|\mu|\lesssim1$,
since $H_\mu\gtrsim|\mu|I$ and the spectral support is bounded.
Thus all central cutoffs have support of bounded measure and
derivatives of order $l$ bounded by $C_l B^{-l}$.

\emph{Position and magnetic momentum.}
For a given $\mu$ in the support we abbreviate $J=J_\mu$,
$H=H_\mu$ and use $\Pi$ as in \eqref{mag}. Given $T\ge0$ let
$B_0=B/(1+T/N)$.
For a Schwartz function $v$ let $p_j(v)$ be the sum of the $L^2_z$
norms of all ordered products of at most $j$ components of
$(B_0z,\Pi)$ applied to $v$, including the empty product.
For the time evolution we introduce the matrix
\begin{equation}\label{ct}
 C_t:=2\int_0^t e^{-2\sigma J}\dd\sigma .
\end{equation}
We have
\begin{equation}\label{move}
 \sup_{|t|\le T}B_0\|C_t\|\lesssim1 .
\end{equation}
Indeed, $e^{-2tJ}$ is orthogonal, so $\|C_t\|\le2|t|$,
which suffices if $B=1/N$. On an annulus,
$C_t=J^{-1}(I-e^{-2tJ})$ by \eqref{ct}, and
$B\|J^{-1}\|\lesssim1$ by \eqref{e053}. This is precisely
where nondegeneracy is required.

The commutator identities $\ii[H,z]=2\Pi$ and
$\ii[H,\Pi]=2J\Pi$, together with $C'_t+2C_tJ=2I$ from
\eqref{ct}, show that each component of
\begin{equation}\label{comm}
 B_0(z-C_t\Pi),\qquad e^{-2tJ}\Pi
\end{equation}
commutes with $\partial_t+\ii H$. The change of variables from $(B_0z,\Pi)$ to the pair in \eqref{comm} and its inverse are uniformly
bounded by \eqref{move}.
The same uniform control holds for ordered products of any fixed length, without
interchanging any two factors. We apply the $L^2$ energy
inequality to each product acting on a smooth Schwartz-valued
function $v(t)$. For $|t|\le T$ we obtain
\begin{equation}\label{ener}
 p_j(v(t))\lesssim_j p_j(v(0))+
       \int_{-|t|}^{|t|}p_j((\partial_\sigma+\ii H)v(\sigma))\dd\sigma .
\end{equation}

\emph{Central derivatives.}
We consider $h_t(z,\mu)=\wh K_{\exp(-(1+\ii t)\Lop)}(z,\mu)$, so
$(\partial_t+\ii H)h_t=0$. The map $(t,\mu)\mapsto h_t(\cdot,\mu)$
is smooth with values in $\Sch(\R^m)$ by Hulanicki's theorem,
using a fixed cutoff on the negative spectral half-line.
All $p_j(\partial_\mu^\nu h_0)$ are uniformly bounded.
For $1\le|\beta|\le2$, each term of $\partial_\mu^\beta H$
is a product of two components of $z$ and $\Pi$ with exactly
$|\beta|$ position factors, up to fixed coefficients. Hence
\[
 p_j((\partial_\mu^\beta H)v)\lesssim_j B_0^{-|\beta|}p_{j+2}(v),
 \qquad \partial_\mu^\beta H=0\quad (|\beta|>2).
\]
Differentiating the evolution equation in $\mu$ and applying
\eqref{ener} on $[-T,T]$ with $B_0$ independent of time, we
obtain by induction on $|\nu|$, simultaneously for all $j$,
\[
 \sup_{|t|\le T}p_j(\partial_\mu^\nu h_t)
       \lesssim_{j,\nu}((1+T)/B_0)^{|\nu|}.
\]
Indeed each inhomogeneous term has $|\beta|\ge1$ derivatives
on $H$ and $|\nu|-|\beta|$ on $h_t$. After integration its contribution is bounded by
$C T B_0^{-|\beta|}((1+T)/B_0)^{|\nu|-|\beta|}$,
which has the required bound. Taking $T=|t|$ and replacing each
$B_0z$ by $Bz$ introduces a factor at most $(1+|t|/N)^j$. In particular
\begin{equation}\label{eheat}
 \|(1+B|z|)^j\partial_\mu^\nu h_t\|_{L^2_z}
 \lesssim_{j,\nu}(1+|t|/N)^{j+|\nu|}((1+|t|)/B)^{|\nu|}.
\end{equation}

\emph{Kernel bounds.}
For $g_s(v)=e^v\psi(N(1-v/s))$, Fourier inversion yields
\[
 \psi(N(1-\Lop/s))=\frac1{2\pi}\int_\R
     \wh g_s(-t)e^{-(1+\ii t)\Lop}\,dt,\qquad
 |\wh g_s(t)|\lesssim_L N^{-1}(1+|t|/N)^{-L}.
\]
After integration and multiplication by the central cutoff, the
central Fourier transform of the resulting kernel has $\nu$th
derivative bounded in $L^2_z$ by $C_{j,\nu}(N/B)^{|\nu|}$ even
after multiplication by $(1+B|z|)^j$, by \eqref{eheat}.
Plancherel in the central variables gives the required weighted
$L^2$ bound at scale one. Dilation proves \eqref{ann}.

For $R\le N$, we use the box with horizontal and central sizes
$C N^\eta(1+a)$ and $C N^{2\eta}(1+ar)$, respectively.
For $x\in\bx$ and $y$ outside this box the weight in \eqref{ann}
at $y^{-1}x$ is $\gtrsim N^\eta$, since the central cross term is
$O(|y_z|)$ and $a\le ar$. As $1/p'=1/2+b$, H\"older's inequality
and \eqref{ann} with exponent $M+d+1$ bound the $L^{p'}$ norm
of the discarded kernel by
\[
 C_M N^{-\eta M} R^{Q/2}(a^m(ar)^k)^b\lesssim_M N^{Q-\eta M}.
\]
For $R>N$, $a=r<1$, the weight is $\gtrsim N^\eta/r$ whenever
$\rho_G(y)> C N^\eta$ and $x\in\bx$. The same argument gives
\[
 C_M(r/N^\eta)^M R^{Q/2}r^{Qb}
 \le C_M N^{Q/2-\eta M}\qquad (M\ge Q/2).
\]
By taking $M$ sufficiently large and applying H\"older's
inequality before taking the supremum, we obtain the asserted
uniform bound for the contribution from outside the box.
\end{proof}

\subsection{Multipliers supported in a spectral annulus}
We prove Proposition~\ref{posm} using the weighted kernel
estimate \eqref{ann} from Lemma~\ref{loc}. In conjunction with truncated restriction
estimates, the bounds control the part of the operator associated
with each central frequency annulus.

\begin{proof}[Proof of Proposition~\ref{posm}]
Recall $\beta$ from \eqref{qk}. We use the continuous representative
of $F$, which exists since $s>d\beta\ge d/(k+1)>1/2$.
Let $(\varphi_N)_{N\ge1}$ be a smooth inhomogeneous dyadic partition
of the Fourier variable, and fix $\chi\in C_c^\infty((0,\infty))$
equal to one on $[1/2,2]$. Set
$F_N=\chi(\varphi_N\wh F)^\vee$ and $c_N=\|\varphi_N\wh F\|_2$.
Then $\|F_N^{(j)}\|_2\lesssim_j N^j c_N$. For $a>0$ put
\[
 \|F_N\|_{a,2}^2=a^{-1}\sum_{l\in\mathbb Z}
 \sup_{[l/a,(l+1)/a]}|F_N|^2
 \le\|F_N\|_2^2+2a^{-1}\|F_N\|_2\|F_N'\|_2
 \lesssim(1+N/a)c_N^2 .
\]
We use a smooth dyadic partition $\kappa(a|D_u|)$ of the nonzero
central frequencies, with $\kappa\in C_c^\infty((1/2,2))$.
Since $m>k$, our exponent satisfies both restrictions in
Niedorf~\cite[Theorem~1.1, (1.6)]{Nie26a}. For $q=1$ the estimate follows from Niedorf~\cite[Lemma~5.1]{Nie26a},
which also covers $k=1$.
Bounding the $L^2$ norm in
that theorem by the discrete norm gives
\[
 \|F_N(\Lop)\kappa(a|D_u|)\|_{q\to2}
 \lesssim a^{-k\beta}(1+N/a)^{1/2} c_N.
\]
Only $a\gtrsim1$ occur by \eqref{e053}. We combine all $a\ge N$
into one smooth low central cutoff indexed by $a=N$, with value one
at $\mu=0$. The value at zero does not affect the direct integral.
Summation over the constituent annuli yields the bound
$O(N^{-k\beta}c_N)$. We denote the resulting operators by
$T_{N,a}$, where $a\lesssim N$.

For each $M$, Cauchy--Schwarz with the additional weight
$(1+|t|/N)^{-1}$ and Plancherel give
\[
 \int_\R |\wh{e^{(\cdot)}F_N}(t)|(1+|t|/N)^M\,dt
 \lesssim_M N^{1/2} c_N .
\]
Hence, applying the argument for \eqref{ann} at $R=1$, we obtain
$\|(1+|z|/a+|u|/(aN))^M K_{T_{N,a}}\|_2\lesssim_M N^{1/2}c_N$.
For $\eta>0$, the $L^1$ norm of the kernel outside the centered
box $D$ of radii $aN^\eta$ and $aN^{1+2\eta}$ is $O_{\eta,H}(N^{-H}c_N)$
for every $H>0$.

Writing $D^j$ for the $j$-fold product, we have $|D^j|\lesssim_j |D|$ for fixed
$j$, since $(aN^\eta)^2\le aN^{1+2\eta}$ and the group law \eqref{grp} has a bilinear central term. A maximal disjoint family of left translates
$x_iD$ gives a covering by $x_i D^2$ since $D$ is symmetric.
The $x_iD^3$ have bounded overlap, as those containing $x$ have
disjoint $x_iD\subset xD^4$. We use a measurable partition
subordinate to the covering by the sets $x_iD^2$.
For the function on each set in the partition, we estimate the
output on $x_iD^3$ by H\"older's inequality and the $L^q$ to
$L^2$ estimate. The absolute values of the remaining outputs
sum to at most $|f|*(\one_{G\setminus D}|K_{T_{N,a}}|)$.
Consequently, apart from the rapidly decreasing error,
\begin{align*}
 \|T_{N,a}\|_{q\to q}
 &\lesssim |D|^\beta a^{-k\beta}(N/a)^{1/2} c_N \\
 &\lesssim N^{\eta Q\beta+k\beta+1/2}a^{m\beta-1/2} c_N
 \le N^{d\beta+\eta Q\beta}c_N ,
\end{align*}
since $\beta\ge1/(k+1)$ and $m\ge k+1$.
Here we used bounded overlap to sum the $q$th powers of the
local estimates and Young's inequality for the tail.
Since there are $O(\log(2N))$ terms in the sum over $a$, we
choose $\eta>0$ with $d\beta+\eta Q\beta<s$ and sum over $N$
using Cauchy--Schwarz and
$\sum_N N^{2s}c_N^2\lesssim\|F\|_{H^s}^2$.
As $s>1/2$, the Fourier decomposition also converges uniformly,
so this sum agrees with the spectral calculus.
To prove the assertion about the individual means, we take
$d\beta<s<\delta+1/2$ and apply the multiplier estimate to a smooth
localization of $(1-\lambda)_+^\delta$ near $\lambda=1$.
This localized power belongs to $H^s$ by summing
the $O(N^{s-1/2-\delta})$ Sobolev norms of its dyadic pieces.
The remaining smooth multiplier has a Schwartz kernel. Dilation
and duality therefore yield the desired uniform estimates.
\end{proof}

\section{The local maximal estimate and convergence}\label{sum}
We now prove Theorem~\ref{main}(ii) by combining the spatial
localization and spectral projection bounds at the scales from
Section~\ref{sloc}. We first estimate the supremum over radii at
least one for Schwartz functions.

\subsection{Estimates for the dyadic spectral pieces}
We work with the operators $T_s$ in \eqref{ts}.
Here $R$ indexes a dyadic interval $[R,2R]$, parametrized by
$R\sqrt s$ with $1\le s\le4$. For $1\le R\le N$, we use
H\"older's inequality on the box in Lemma~\ref{loc}, followed
by \eqref{lt}. Apart from a factor $C N^{\eta Qb}$ and the
rapidly decreasing error, the norm from
$L^p$ to $L^2(\bx)$ for $1\le a\le r$ is bounded by
\begin{equation}\label{e061}
 r^{kb-1/2} a^{db} \min\{1,(R/a)^{k/2}\}.
\end{equation}
For the low central frequencies we obtain the same expression with
$a=r$. For $a<1$ the estimate
is $C\max(1,ar)^{kb-1/2}\lesssim N^{D(p)}$, since
$1\le\max(1,ar)\le N$ and $A(p)-(kb-1/2)=mb/2+1/4$.
We now maximize the expression in \eqref{e061} subject to
$Rr=N$.
\begin{itemize}
\item For $r\le R$, the largest value is $r^{Qb-1/2}$ at $a=r$.
Since $r\le\sqrt N$, this is at most $\max(1,N^{A(p)})$.
\item For $R\le r$ the only candidates are $a=R$ and $a=r$ by
monotonicity on each piece. The former gives
$r^{kb-1/2}R^{db}=N^{A(p)}(R/r)^{mb/2+1/4}\le N^{A(p)}$. The latter gives
$R^{k/2}r^{C(p)}$, bounded by $\max(N^{A(p)},N^{C(p)})$
by checking $r=\sqrt N$ and $r=N$.
\end{itemize}
There are $O(\log^2(2N))$ pairs of scales. Thus the loss over $N^{D(p)}$
can be made $O_\eps(N^\eps)$ for any $\eps>0$.

By Lemma~\ref{loc}, for all $R>N$ we may restrict the function
to $\rho_G\le C N^\eta$ with a rapidly decreasing error.
For the localized function $g$ we have
\[
 \left\|\sup_{t>0}|\psi(N(1-\Lop/t^2))g|\right\|_2\lesssim\|g\|_2.
\]
This follows from Horwich and Martini~\cite[Proposition~3.2]{HM21}
with width $h=2/N$ and dilation parameter $t^{-2}$. Indeed
$v\mapsto\psi(N(1-v))$ is real, is supported in $[1-h,1]$
and has derivatives of order $j$ bounded by $C_jh^{-j}$,
as required by \cite[(1.9)]{HM21}.
H\"older's inequality on the localization region gives
$\|g\|_2\lesssim N^{\eta Qb}\|f\|_p$.

To sum the estimates, we first choose $0<\eps<\delta-D(p)$
and then take $\eta>0$ small enough to absorb both $N^{\eta Qb}$ and the logarithmic
loss into $C_\eps N^\eps$. By the triangle inequality the contribution
of the terms near the boundary is at most
\[
 C_\eps\|f\|_p\sum_{\substack{N\ge8\\N\ \mathrm{dyadic}}}N^{-\delta+D(p)+\eps}
 \lesssim\|f\|_p.
\]
The smooth low frequency term is controlled by the
Hardy--Littlewood maximal function by \cite[Lemma~2.1]{HM21},
using the Schwartz kernel at unit scale. Its local $L^2$ bound
follows from the global $L^p$ estimate and H\"older.
To justify summation before taking the supremum, we first consider
radii in any compact subinterval of $(0,\infty)$. The
remainder after $N_0$ has multiplier norm $O(N_0^{-\delta})$
and a common bounded spectral support. Inserting a fixed smooth
output cutoff gives uniform convergence in space and radius
for Schwartz inputs by the $L^2$ spectral theorem. This proves
\eqref{max} for radii at least one.

\subsection{Integrability of the Bochner--Riesz kernel}
In order to identify the maximal means on arbitrary $L^p$ data,
we establish the exact range of absolute convergence of the
convolution formula. This also clarifies when that formula is
available for the divergence examples.
\begin{proof}[Proof of Proposition~\ref{kern}]
By scaling take $R=1$. For $T_1=\psi(N(1-\Lop))$ consider the
annular pieces $\mathcal V T_1$ of Section~\ref{sloc}, where
$a\gtrsim1$ and $a\le N$. By Niedorf~\cite[Lemma~5.1]{Nie26a},
\[
 \|K_{\mathcal V T_1}\|_2
 \lesssim a^{-k/2}\|\psi(N(1-\cdot))\|_2
 \lesssim a^{-k/2}N^{-1/2}.
\]
Indeed the spectral support lies in a fixed compact subinterval of
$(0,\infty)$, the central cutoff is a fixed smooth bump at scale
$a^{-1}$, and the $L^1$ to $L^2$ estimate applies to an approximate
identity. Summing over dyadic $a\ge N$ gives the same bound with
$a=N$ for the low central piece. Outside the box in the proof of
Lemma~\ref{loc}, the weighted estimate \eqref{ann} yields
arbitrary decay in $L^{p'}$. On the box, H\"older's inequality
introduces a factor at most $C N^{\eta Qb}(a^dN^k)^b$. Thus,
apart from $N^{\eta Qb}$, the bound is
\[
        N^{kb-1/2}a^{db-k/2}.
\]
At the endpoints $a=1,N$ the powers of $N$ are $kb-1/2$ and
$C(p)$, respectively. The finitely many scales below one obey
the first bound as well. For every $\eps>0$, summation in $a$
with $\eta$ sufficiently small gives
$\|K_{T_1}\|_{p'}\lesssim_\eps
N^{\max\{kb-1/2,C(p)\}+\eps}$. Multiplying by $N^{-\delta}$ and
summing proves sufficiency. The smooth term has a Schwartz kernel.
The kernel sum represents the spectral multiplier, by testing on
Schwartz functions and using dominated convergence on $L^2$.
This also works at $\delta=0$ since the partition has bounded
overlap and vanishes at the edge.

Conversely, the distant annuli in \eqref{e043} with $R=1$ rule out
$\delta\le C(p)$, as the value at the identity grows at least as $M$
while the $L^p$ norm of the test function is $O(M^{1/p})$. The second restriction comes
from the bottom of the spectrum of $H_\mu$. Put
$\Lambda(\mu)=\tfrac12\operatorname{tr} A_\mu$. By the oscillator
decomposition in Section~\ref{sosc}, the lowest energy is $\Lambda(\mu)$
and the gap above it is at least $2c|\mu|$ by \eqref{e053}.
Indeed the planar frequencies are the positive singular values of
$J_\mu$, counted once per plane, and the oscillator levels along
a plane of frequency $b_j$ are $(2l+1)b_j$, $l\ge0$.
The level surface $\Sigma=\{\Lambda=1\}$ is smooth and compact
since $\Lambda$ is positive and homogeneous of degree one, and the
positive matrix square root is smooth away from $\mu=0$.
Let $\mu_0\in\Sigma$ maximize $|\mu|$, and set
$\nu_0=\mu_0/|\mu_0|$. The height $\nu_0\cdot\omega$ on $\Sigma$
has a nondegenerate maximum there, since
$2\mu_0\cdot(\omega-\mu_0)\le-|\omega-\mu_0|^2$.

We take a smooth central frequency cutoff $\zeta_0$ supported
near $\mu_0$ and equal to one there. On this support only the ground
projection contributes. Its twisted convolution kernel is obtained
by multiplying \eqref{e017} by $e^{t\Lambda(\mu)}$ and sending
$w=t\to\infty$. The spectral theorem gives the projection, and
the formula converges locally uniformly to
$(2\pi)^{-m/2}(\det A_\mu)^{1/2}
\exp(-\langle A_\mu z,z\rangle/4)$.
The uniform gap identifies this limit after localization, by
testing the kernels on compactly supported functions.
Writing $\mu=r\omega$, $\omega\in\Sigma$, we thus have
\[
 [\zeta_0(D_u)K_1](z,t\nu)
   =\int_\Sigma\int e^{\ii tr\nu\cdot\omega}(1-r)_+^\delta
                a(r,\omega,z)\dd r\dd\omega ,
\]
with smooth amplitude supported near $(1,\mu_0)$, nonzero there
uniformly for $|z|\le1$. For unit $\nu$ close to $\nu_0$ we have
$\nu\cdot\omega\gtrsim1$ on the support. After factoring out
$e^{\ii t\nu\cdot\omega}$ the inner integral is
\[
 t^{-1-\delta}\left(
 \frac{\Gamma(1+\delta)e^{-\ii\pi(1+\delta)/2}}
      {(\nu\cdot\omega)^{1+\delta}}a(1,\omega,z)+O_{C^l}(t^{-1})\right).
\]
To see this, put $q=1-r$, $y=t\nu\cdot\omega$ and write
$a(1-q,\omega,z)=a(1,\omega,z)e^{-q}+q b_0(q,\omega,z)$ for
$q\ge0$, with $b_0$ smooth and rapidly decreasing. The first term
gives $a(1,\omega,z)\Gamma(1+\delta)(1+\ii y)^{-1-\delta}$.
The $j$th $y$-derivative of the remainder is
$O(y^{-2-\delta-j})$ by splitting smoothly at $q=1/y$ and integrating
by parts more than $2+\delta+j$ times on the upper part.
This also covers angular derivatives since $y\sim t$.
The support may be chosen sufficiently small so that for each
such $\nu$ there is precisely one critical point in the patch,
where the cutoff equals one.
Stationary phase on $\Sigma$ now gives a lower bound
$c t^{-\delta-(k+1)/2}$ in modulus on this cone for all large $t$,
uniformly in $|z|\le1$. For $k=1$ the angular integral is a single
term. Since $\zeta_0(D_u)$ is bounded on $L^{p'}$, integrability
requires $p'(\delta+(k+1)/2)>k$, as claimed.
\end{proof}

\subsection{Small radii and convergence}
Having established the maximal estimate for radii at least one
on Schwartz functions, we use the kernel criterion to treat
the remaining radii and extend the result to all $L^p$ functions.
Suppose again that $\delta>D(p)$, with $D(p)$ as in
\eqref{crit}. By \eqref{ekern} in Proposition~\ref{kern},
$K_1\in L^{p'}$, including $K_1\in L^1$ when $p=\infty$.
Consequently
\begin{equation}\label{small}
 K_R=R^Q K_1\circ\dil_R,\qquad
 |(f*K_R)(x)|\le R^{Q/p}\|K_1\|_{p'}\|f\|_p .
\end{equation}
This bounds the entire supremum for $0<R\le1$. The means are
absolutely convergent convolutions, jointly continuous in $(x,R)$
for $R>0$ by continuity of translations and dilations on $L^{p'}$,
where $p'<\infty$. If $K_\varphi$ is a cutoff kernel as in the
introduction then $K_\varphi*K_R=K_R$ by the spectral calculus.
Associativity follows by H\"older and Young, giving the same definition
on the common domain.

For $p<\infty$, density and Fatou's lemma extend \eqref{max} to general data on the
countable set of rational radii, using \eqref{small} and continuity.
A finite covering by translates proves it on each bounded set.
For $g\in\Sch(G)$ the convergence is uniform in space, since
\[
 \|B_R^\delta g-g\|_\infty\lesssim
 \|(B_R^\delta-I)(1+\Lop)^s g\|_2\longrightarrow0
 \qquad(s>Q/4).
\]
This uses the $L^2$ kernel bound from Section~\ref{sosc}
and dominated convergence in the spectral theorem. For $p<\infty$ and general $f\in L^p$ the
$L^2(E)$ norm of $\limsup_{R\to\infty}|B_R^\delta f-f|$ is at most
$C_E\|f-g\|_p$ by \eqref{max} and H\"older, so density proves
convergence almost everywhere. Finally, for $p=\infty$,
\eqref{small} gives the global maximal bound. On each box we apply the convergence result for $p=2$ to
the restriction of $f$ to a larger box containing a neighborhood
of the first. The complementary term tends to zero
uniformly there by the $L^1$ tail of $K_1$ and dilation.
\hfill$\square$

\subsection{Limitations and further questions}
The sharp convergence criterion $\delta>D(p)$ of
Corollary~\ref{sharp}, with $D(p)$ defined in \eqref{crit}, and
the necessary conditions \eqref{eobs} leave the global maximal
problem open in the intermediate range.
For $p$ in \eqref{eint} the obstruction $A(p)$ determines
almost everywhere convergence on M\'etivier groups. Does
$\delta>A(p)$ suffice for the global $L^p$ maximal inequality
on $\HH^n$ in this range? Already at $p=3$ on $\HH^1$ this asks for
every $\delta>1/12$. For $p>2m/(m-1)$ the necessary condition
$\delta\ge\gamma_d(p)$ for a single mean is strictly stronger
than the local threshold at finite $p$. When
$2m/(m-1)<p<q_k'$ and the available individual bounds do not
apply, the sufficiency of every $\delta>\gamma_d(p)$ remains
a separate question. In particular we draw no conclusion at
$\delta=\gamma_d(p)>A(p)$ from the strict inequality at $A(p)$.

On a general step-two group the trace bounds of Section~\ref{strac}
remain available. In Section~\ref{sloc}, however, we use the
nondegeneracy hypothesis through the lower bound on $A_\mu$
in \eqref{e053}. When
$J_\mu$ can be singular, localization must take account of the
directions in its kernel. In \eqref{move} the relevant quantity
is $\|C_t\|$, with $C_t$ defined in \eqref{ct}, which grows like $|t|$ on $\ker J_\mu$. One can
still use the shorter length in directions with singular values
comparable to $|\mu|$. Which additional geometric data control
the local maximal threshold in that case?

\phantomsection
\pdfbookmark[1]{Acknowledgements}{acks}
\section*{Acknowledgements}
\noindent S.-C. Mao is supported by the China Postdoctoral Science
Foundation (Grant No.~2026M793367).  Y.~Zhang is supported by the European Research Council under the European Union's Horizon 2020 research and innovation programme (grant agreement No.~945655, GEOSUB).

\bigskip
\noindent\textbf{Competing interests.}
The authors declare no competing interests.

\bigskip
\noindent\textbf{Data availability.}
No datasets were generated or analyzed in this study.

\bigskip
\noindent\textbf{AI declaration.}
The authors used AI tools to assist with the preliminary investigation and the manuscript revision.

\begingroup
\pdfbookmark[1]{References}{refs}

\endgroup

\bigskip\bigskip
\noindent{Sheng-Chen Mao} \\
School of Mathematics and Statistics, Lanzhou University,\\
No.~222 Tianshui South Road, Lanzhou 730000, P.~R. China\\
\textit{Emails:} \href{mailto:maoshengchen@lzu.edu.cn}{maoshengchen@lzu.edu.cn};\quad
\href{mailto:maosci@163.com}{maosci@163.com}

\bigskip
\noindent{Ye Zhang}\\
SISSA, Via Bonomea 265, 34136 Trieste, Italy\\
\textit{Email:} \href{mailto:yezhang@sissa.it}{yezhang@sissa.it};\quad
\href{mailto:zhangye0217@gmail.com}{zhangye0217@gmail.com}

\end{document}